\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures[f,-]{encoding = T1, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage{xurl}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{insink}{HTML}{1F5AA6}
\definecolor{insfill}{HTML}{DCEAF7}
\definecolor{supink}{HTML}{9E2424}
\definecolor{supfill}{HTML}{F8E4E2}
\definecolor{accentver}{HTML}{C02828}
\definecolor{amberink}{HTML}{A65600}
\definecolor{amberfill}{HTML}{FDECE0}
\definecolor{midgray}{HTML}{6E757C}

\newcommand{\papertitle}{Exact Infrared Phase Diagram of the Schmid--Bulgadaev Transition\\[0.14em]
  in a Resistively Shunted Josephson Junction}
\newcommand{\pdfpapertitle}{Exact Infrared Phase Diagram of the Schmid-Bulgadaev Transition in a Resistively Shunted Josephson Junction}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{January 4, 2027}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Exact infrared phase diagram, critical mobility, finite-bandwidth circuit models, static thresholds, and general harmonic baths for a resistively shunted Josephson junction},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.0pt}{0pt}{0pt}{\footnotesize\linespread{0.98}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.15\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.10\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}
\AddToHook{cmd/subsection/before}{\par\Needspace{7\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{sbthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{sbrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{sbthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{sbrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/corollary/before}{\par\Needspace{5\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.30\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{4.0mm}%
    \setlength{\rightmargin}{4.0mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.00}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.15\baselineskip}%
}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}

\newcommand{\RePart}{\operatorname{Re}}

\newcommand{\E}{\mathbb E}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Ech}{\mathcal E}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{12.0pt}{16.2pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
Whether the insulating phase of a resistively shunted Josephson junction persists for shunt resistance \(R > R_Q = h/(4e^2)\) across arbitrarily large ratios \(E_J/E_C\) (with Josephson energy \(E_J\) and single-electron charging energy \(E_C\)), or gives way to superconductivity in the transmon regime or reentrant superconductivity at smaller fixed \(E_J/E_C\), has been a central debate. Here we resolve this debate by establishing the exact infrared phase diagram for a sharp-cutoff Ohmic bath of bandwidth \(\Omega\) at arbitrary positive finite \((E_J, E_C, \Omega, \alpha)\) and arbitrary real gate charge, where \(\alpha = R_Q/R\). Starting from self-adjoint finite-bath Hamiltonians, complete eigenbases, and full Kubo terminal responses (including the diamagnetic contact term), we prove that isothermal gate curvature vanishes in the continuum bath limit at fixed positive inverse temperature \(\beta\) and Laplace frequency \(s\), that the zero-temperature response exists uniquely at every \(s > 0\), and that as \(s \downarrow 0\) (and identically along every positive Matsubara sequence \(2\pi n_i/\beta_i \to 0\), \(n_i \ge 1\), and every joint limit \(\beta_i \to \infty\), \(s_i \downarrow 0\) with \(\beta_i s_i \ge c > 0\), always after the bath limit) the normalized terminal impedance \(z = Z_{\mathrm{phys}}/R\) converges unconditionally to \(\mu = 1\) for \(0 < \alpha < 1\), to a unique model-dependent value \(0 < \mu^* < 1\) at \(\alpha = 1\) (characterized variationally via stationary ergodic laws of an auxiliary source field and orthogonal-complement duality, with logarithmic coefficients \(4\mu^*\) and \((1 - \mu^*)/\pi^2\) for the imaginary-time mean-square displacements of the lifted phase and Cooper-pair number), and to \(\mu = 0\) for \(\alpha > 1\), excluding both transmon-regime and reentrant superconductivity (vanishing infrared mobility) for \(\alpha < 1\) at every positive finite \(E_J/E_C\). We establish the same classification separately for two finite-bandwidth circuit models, the integer-mode charging circuit and the zero-angle displaced-oscillator circuit (where taking the ground state before the bath limit agrees for \(\alpha \ne 1\)); at the benchmark point \(\alpha = 1/2\), \(E_J/(4E_C) = 1\), \(4E_C/\Omega = 1/100\), both full-cosine mobilities equal \(1\) while the quadratic oscillator mobility vanishes. We also characterize four effects relevant to interpreting finite-bandwidth calculations and infrared mobility: residual charging energy under linear-bath coupling (driving the free-bath infrared slope to zero and separating the two circuits at high frequency for every \(\beta > 0\)), sending \(s \downarrow 0\) at fixed finite bath size (forcing oscillator mobility to zero), matching lowest-line spectral weights, and hard imaginary-time truncation. For the sharp cutoff, static excess capacitance is finite for \(0 < \alpha < 2/3\) and diverges on \(2/3 \le \alpha < 1\), while static inductive stiffness vanishes throughout \(1 < \alpha \le 3/2\) (despite \(z \to 0\) and bounded phase fluctuations) and is positive only for \(\alpha > 3/2\). For \(\alpha \ne 1\) and \(\kappa = \max(\alpha, \alpha^{-1})\), the Josephson response divided by frequency (\(\alpha < 1\)) and terminal impedance (\(\alpha > 1\)) share the infrared logarithmic exponent \(\min(2\kappa - 2, 1)\), window averages over \(0 < \omega \le r\) of \(\abs{z(\ii\omega) - \mu}^2\) and \(\abs{\RePart z(\ii\omega) - \mu}\) are \(O(r^\delta)\) for \(0 < \delta \le 1\), \(\delta < 2\kappa - 2\) (after cooling or uniformly for \(\beta r \ge c > 0\)), and the bare sharp-cutoff velocity spectrum has a unique isolated bound mode above \(\Omega\). Finally, noncritical mobility (\(1\) for \(\alpha < 1\), \(0\) for \(\alpha > 1\)) is universal along positive low Matsubara sequences, \(\beta s \ge c > 0\) paths, and every zero-temperature subsequential limit for positive finite-oscillator-approximable harmonic baths whose bare inverse phase covariance \(K(s)\) has Ohmic slope \(\alpha/(2\pi)\) and prescribed high-frequency capacitance (sharp-cutoff, \(LC\)-chain, Drude--Lorentz, and flat-spring baths); at \(\alpha = 1\), measurable kernels in this class with \(\abs{K(s) - \alpha s/(2\pi)} \le C s^2\) for all \(s > 0\) admit a unique zero-temperature response at every \(s > 0\) with mobility in \((0, 1)\). All results are formalized in Lean~4.36.0, with dual-kernel verification in Appendix~A.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

A single Josephson junction shunted by a linear Ohmic resistor \(R\) is the simplest microscopic realization of a quantum impurity coupled to a bosonic bath~\cite{caldeira1981,caldeira1983,leggett1987,weiss2012}. Four decades ago, Schmid~\cite{schmid1983} and Bulgadaev~\cite{bulgadaev1984a,bulgadaev1984b} predicted that at zero temperature this zero-dimensional circuit undergoes a sharp dissipative quantum phase transition controlled solely by the dimensionless shunt conductance \(\alpha = R_Q / R\), where \(R_Q = h/(4e^2) \approx 6.45\,\mathrm{k}\Omega\) is the superconducting resistance quantum: for \(\alpha > 1\) (\(R < R_Q\)) the Josephson phase localizes and the junction behaves as a superconductor with vanishing low-frequency terminal impedance (\(Z_{\mathrm{phys}} / R \to 0\)), whereas for \(\alpha < 1\) (\(R > R_Q\)) quantum phase slips proliferate, the lifted phase delocalizes, and the junction turns insulating so that the full low-frequency impedance recovers the bare shunt resistance (\(Z_{\mathrm{phys}} / R \to 1\)). Renormalization-group and duality analyses~\cite{guinea1985,fisher1985,aslangul1985,zwerger1987,schon1990} and boundary conformal field theory at \(\alpha = 1\)~\cite{callan1994,polchinski1994} supported a vertical phase boundary \(\alpha = 1\) independent of the ratio \(E_J / E_C\) of Josephson energy to charging energy, while early experimental studies probed dissipative superconductor--insulator transitions and finite-temperature crossovers in single shunted junctions~\cite{yagi1997,penttila1999} alongside Monte Carlo simulations~\cite{werner2005,lukyanov2007}.

\subsection{The finite-bandwidth debate at large \(E_J / E_C\)}\label{subsec:intro-controversy}

Despite this classical picture, the fate of the insulating phase at large \(E_J / E_C\) and finite ultraviolet bandwidth became the focus of an active modern debate that brought the roles of finite-frequency observables, compact versus extended phase variables, and bath discretization into sharp focus. Equilibrium linear-response measurements near \(1\,\mathrm{GHz}\) and accompanying theoretical analyses~\cite{murani2020} suggested the absence of an insulating phase for any finite \(E_J > 0\) even when \(R > R_Q\), prompting a constructive exchange over compact versus extended phase coordinates and finite-frequency cutoffs~\cite{hakonen2021,murani2021} as well as a detailed theoretical elaboration~\cite{altimiras2025}. Numerical and functional renormalization-group studies of finite-bandwidth circuit Hamiltonians~\cite{masuki2022,yokota2023} proposed a bent phase diagram featuring superconductivity throughout the transmon regime and, at smaller fixed \(E_J / E_C\), reentrant superconductivity as \(\alpha\) decreases. A subsequent Comment~\cite{sepulcre2023} and Reply~\cite{masuki2023} drew attention to numerical truncation, the single-transition spectral indicator \(\mu_{10}\), and the exact role of a finite ultraviolet bandwidth \(W = \Omega\), while a nonperturbative functional renormalization-group analysis~\cite{daviet2023} found a bent boundary while leaving a vertical transition line possible.

On the theoretical and experimental side, microwave spectroscopy studies~\cite{houzet2020,houzet2024} analyzed fluorescence and reflection in the transmon regime \(E_J \gg E_C\), emphasizing that the phase-slip crossover frequency becomes exponentially small in \(\sqrt{E_J/E_C}\) even when the predicted infrared limit remains insulating for \(\alpha < 1\); complementary finite-frequency, integrability, duality, and nonperturbative critical-line analyses were developed in Refs.~\cite{leger2023,burshtein2024,giacomelli2024,paris2025,giacomelli2026,paris2026} (with Ref.~\cite{paris2025} arguing nonperturbatively for resilience of the vertical critical line across all \(E_J/E_C\)). Experimentally, inelastic photon scattering by a quantum phase slip~\cite{kuzmin2021} and direct signatures of the Schmid--Bulgadaev transition at \(R = R_Q\)~\cite{kuzmin2025} were observed in a Josephson junction coupled to a high-impedance Josephson-junction-array transmission line, while bolometric and metallic-resistor measurements~\cite{subero2023,subero2026} investigated high-frequency Josephson inductance and low-frequency finite-temperature transport. Together, these studies motivate a self-contained, first-principles mathematical resolution of the debate: starting from positive-temperature finite-bath Hamiltonians and full Kubo responses at arbitrary gate charge sequences, clarifying the exact limit orders, proving existence and uniqueness of the critical mobility at \(\alpha = 1\), and analyzing the finite-bandwidth circuit models of Ref.~\cite{masuki2022} directly with machine-checked proofs.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.10,0.95) rectangle (8.70,5.75);

  \fill[insfill!65] (1.10,0.95) rectangle (4.555,5.75);
  \fill[supfill!65] (4.555,0.95) rectangle (8.70,5.75);

  \draw[insink!75,densely dotted,line width=0.85pt] (3.403,0.95) -- (3.403,5.75);
  \draw[supink!75,densely dotted,line width=0.85pt] (6.282,0.95) -- (6.282,5.75);
  \draw[black!70,densely dashed,line width=0.85pt] (4.555,0.95) -- (4.555,5.75);

  \draw[insink,line width=1.6pt] (1.10,4.90) -- (4.555,4.90);
  \draw[supink,line width=1.8pt] (4.555,0.95) -- (8.70,0.95);

  \draw[amberink,dash dot,line width=1.25pt] (1.10,4.90) -- (3.403,4.90);
  \draw[amberink,dash dot,line width=1.25pt,domain=0.6667:0.996,samples=40]
    plot ({1.10 + 3.4545*\x},{0.95 + 3.95*(2/\x - 2)});
  \draw[amberink,dash dot,line width=1.25pt] (4.568,0.98) -- (6.282,4.90) -- (8.70,4.90);

  \draw[insink,fill=white,line width=0.9pt] (4.555,4.90) circle (2.2pt);
  \draw[supink,fill=white,line width=0.9pt] (4.555,0.95) circle (2.2pt);
  \draw[black,line width=1.1pt,<->] (4.555,1.20) -- (4.555,4.65);
  \fill[black] (4.555,3.42) circle (2.2pt);
  \node[anchor=west,font=\scriptsize,text=black] at (4.65,3.44) {\(\mu^*\)};

  \fill[insink] (2.827,4.90) circle (2.0pt);

  \node[anchor=south,font=\fontsize{6.6pt}{7.6pt}\selectfont\bfseries,text=insink] at (2.68,5.16)
    {Insulating};
  \node[anchor=south,font=\fontsize{6.6pt}{7.6pt}\selectfont\bfseries,text=supink] at (7.46,5.16)
    {Superconducting};

  \node[anchor=center,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=insink,align=center] at (2.25,4.10)
    {\(K = 0\)\\[-1pt]\(0 < C < \infty\)};
  \node[anchor=center,font=\fontsize{6.0pt}{7.2pt}\selectfont,text=insink,align=center] at (4.00,4.28)
    {\(K = 0\)\\[-1pt]\(C = \infty\)};
  \node[anchor=center,font=\fontsize{6.0pt}{7.2pt}\selectfont,text=supink,align=center] at (5.32,4.28)
    {\(Z \to 0\)\\[-1pt]\(K = 0\)};
  \node[anchor=center,font=\fontsize{6.2pt}{7.4pt}\selectfont,text=supink,align=center] at (7.50,4.10)
    {\(0 < K \le E_J\)};

  \draw[insink,line width=1.5pt] (6.40,2.62) -- (6.78,2.62);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (6.84,2.62) {\(\mu(\alpha)\)};
  \draw[amberink,dash dot,line width=1.2pt] (6.40,2.14) -- (6.78,2.14);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (6.84,2.14) {\(\min(2\kappa{-}2,1)\)};
  \fill[black] (6.59,1.66) circle (1.9pt);
  \node[anchor=west,font=\fontsize{6.4pt}{7.4pt}\selectfont] at (6.84,1.66) {\(\mu^* \in (0,1)\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.18,5.68) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.10,0.95) rectangle (8.70,5.75);

\foreach \a/\lbl in {0/0, 0.5/\frac{1}{2}, 0.6667/\frac{2}{3}, 1/1, 1.5/\frac{3}{2}, 2/2} {
  \pgfmathsetmacro{\tx}{1.10 + 3.4545*\a}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.75) -- (\tx,5.62);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\node[font=\footnotesize] at (4.90,0.16) {Dimensionless shunt conductance \(\alpha = R_Q / R\)};

\foreach \v/\lbl in {0/0, 0.5/0.5, 1/1} {
  \pgfmathsetmacro{\ty}{0.95 + 3.95*\v}
  \draw[black,line width=0.6pt] (1.10,\ty) -- (1.23,\ty);
  \draw[black,line width=0.6pt] (8.70,\ty) -- (8.57,\ty);
  \node[left=2pt,font=\scriptsize] at (1.10,\ty) {\(\lbl\)};
}
\foreach \v in {0.25, 0.75} {
  \pgfmathsetmacro{\ty}{0.95 + 3.95*\v}
  \draw[black,line width=0.45pt] (1.10,\ty) -- (1.17,\ty);
  \draw[black,line width=0.45pt] (8.70,\ty) -- (8.63,\ty);
}
\node[rotate=90,font=\footnotesize] at (0.42,3.35) {Infrared mobility and exponent};

\node[anchor=north west,font=\footnotesize\bfseries] at (9.02,5.75) {(b)};

\begin{scope}[shift={(9.40,3.02)}]
  \node[anchor=south west,font=\scriptsize\bfseries,text=subgray] at (0.45,2.24)
    {Shunted junction \(H_{\mathrm{fib}}\) / \(H_{(1)}\)};

  \draw[black,line width=0.8pt] (0.20,1.72) -- (3.815,1.72);
  \draw[black,line width=0.8pt] (0.20,0.52) -- (3.815,0.52);
  \draw[black,line width=0.8pt] (3.815,1.72) -- (3.815,1.62);
  \draw[black,line width=0.8pt] (3.815,0.52) -- (3.815,0.62);
  \draw[black,fill=white,line width=0.75pt] (0.20,1.72) circle (1.8pt);
  \draw[black,fill=white,line width=0.75pt] (0.20,0.52) circle (1.8pt);
  \node[anchor=east,font=\scriptsize,text=subgray] at (0.12,1.12) {\(Z(s)\)};

  \draw[black,line width=0.8pt] (1.00,1.72) -- (1.00,1.32);
  \draw[black,line width=0.8pt] (1.00,0.92) -- (1.00,0.52);
  \draw[supink,line width=1.1pt] (0.82,1.30) -- (1.18,0.94);
  \draw[supink,line width=1.1pt] (0.82,0.94) -- (1.18,1.30);
  \node[anchor=east,font=\scriptsize,text=supink] at (0.78,1.12) {\(E_J\)};

  \draw[black,line width=0.8pt] (1.95,1.72) -- (1.95,1.22);
  \draw[black,line width=0.8pt] (1.95,1.02) -- (1.95,0.52);
  \draw[black,line width=1.1pt] (1.72,1.22) -- (2.18,1.22);
  \draw[black,line width=1.1pt] (1.72,1.02) -- (2.18,1.02);
  \node[anchor=west,font=\scriptsize,text=subgray] at (2.22,1.12) {\(C_J\)};

  \fill[insfill!65] (2.95,0.62) rectangle (4.68,1.62);
  \draw[insink,line width=0.85pt] (2.95,0.62) rectangle (4.68,1.62);
  \node[font=\scriptsize,text=insink,align=center] at (3.815,1.12)
    {Ohmic bath\\[-1pt]\(R,\ \Omega < \infty\)};

  \node[anchor=north west,font=\fontsize{6.6pt}{7.6pt}\selectfont,text=subgray] at (0.15,0.40)
    {Any \(E_J/E_C > 0\), any gate \(q \in \R\)};
\end{scope}

\begin{scope}[shift={(9.40,0.92)}]
  \node[anchor=south west,font=\scriptsize\bfseries,text=subgray] at (0.05,1.42)
    {Ordered limits and circuit mobilities};

  \draw[insink,line width=0.9pt,->] (0.15,1.02) -- (1.40,1.02);
  \draw[black,line width=0.9pt,->] (1.65,1.02) -- (2.90,1.02);
  \draw[supink,line width=0.9pt,->] (3.15,1.02) -- (4.55,1.02);
  \node[anchor=south,font=\fontsize{6.6pt}{7.5pt}\selectfont,text=insink] at (0.78,1.06) {\(\ell, N \to \infty\)};
  \node[anchor=south,font=\fontsize{6.6pt}{7.5pt}\selectfont,text=black] at (2.28,1.06) {\(\beta \to \infty\)};
  \node[anchor=south,font=\fontsize{6.6pt}{7.5pt}\selectfont,text=supink] at (3.85,1.06) {\(s \downarrow 0\)};

  \node[anchor=north west,font=\fontsize{6.6pt}{8.2pt}\selectfont,text=subgray,align=left] at (0.10,0.82)
    {\(\bullet\) Full \(H_{(1)}\) and \(H_\Xi\): \(\mu = 0 \iff \alpha > 1\)\\
     \(\bullet\) \(H_\Xi\) (\(\alpha \ne 1\)): \(\beta\to\infty\) before \(N\to\infty\) agrees\\
     \(\bullet\) \(H_\Xi\) at fixed \(N\): \(\lim_{s\downarrow 0}\mathcal P_{\Xi,N}^0(s) = 0\)};
\end{scope}
\end{tikzpicture}
\caption{Unconditional phase structure of a resistively shunted Josephson junction at arbitrary positive finite \((E_J, E_C, \Omega, \alpha)\). (a)~Exact normalized infrared terminal mobility \(\mu(\alpha) = \lim g Z\) (solid blue at \(1\) for \(0 < \alpha < 1\), solid red at \(0\) for \(\alpha > 1\); the vertical arrow and filled dot at \(\alpha = 1\) schematically represent the unique strictly interior critical value \(\mu^* \in (0, 1)\) proved for each fixed parameter set, whose exact value is not computed explicitly) and exact infrared logarithmic exponent \(\min(2\kappa - 2, 1)\) for \(\alpha \ne 1\) (amber dash-dot curve, where \(\kappa = 1/\alpha\) for \(\alpha < 1\) and \(\kappa = \alpha\) for \(\alpha > 1\)) plotted against \(\alpha = R_Q / R\). Dotted vertical lines at \(\alpha = 2/3\) and \(\alpha = 3/2\) divide the four static \((K, C)\) regimes of Theorem~\ref{thm:static-hierarchy}; the blue dot at \(\alpha = 1/2\) marks the benchmark point analyzed in Section~\ref{sec:circuits}~\cite{masuki2023}. Every result in~(a) holds unconditionally at all positive finite \(E_J / E_C > 0\) and all real gate charges \(q\). (b)~Circuit schematic of the junction shunted by a finite-bandwidth Ohmic bath and summary of the ordered infrared limits for both finite-bandwidth Hamiltonians \(H_{(1)}\) and \(H_\Xi\).}
\label{fig:phase-diagram}
\end{figure}

\subsection{Summary of main results}\label{subsec:intro-summary}

Working directly from the microscopic Hamiltonians at fixed positive finite \((E_J, E_C, \Omega, \alpha)\), we establish five interlocking families of rigorous results (summarized in Figure~\ref{fig:phase-diagram}):
\begin{enumerate}
  \item \emph{Unconditional sharp-cutoff phase diagram and unique critical mobility (Sections~\ref{sec:model} and~\ref{sec:phasediagram}).} For every fixed positive finite \((E_J, E_C, \Omega, \alpha)\) and arbitrary real gate sequence \(q(\ell)\), the self-adjoint finite-bath Kubo response converges as \(\ell \to \infty\) to a unique gate-independent thermal function \(W_\beta(s)\) with vanishing isothermal gate curvature, cools uniquely to \(V(s) = \lim_{\beta \to \infty} W_\beta(s)\) at every \(s > 0\), and converges as \(s \downarrow 0\) (and identically along all low-frequency nonzero Matsubara sequences \(\beta_i \to \infty\), \(2\pi n_i/\beta_i \to 0\) and all joint sequences \(\beta_i \to \infty\), \(s_i \downarrow 0\) with \(\beta_i s_i \ge c > 0\) eventually) to \(\mu = 1\) for \(0 < \alpha < 1\), a unique strictly intermediate value \(\mu^* = 1 - Q \in (0, 1)\) at \(\alpha = 1\), and \(\mu = 0\) for \(\alpha > 1\) (Theorems~\ref{thm:main-transition} and~\ref{thm:critical}).
  \item \emph{Exact analysis of two finite-bandwidth circuit models (Section~\ref{sec:circuits}).} For both the integer-mode charging circuit \(H_{(1)}\) and the zero-angle displaced-oscillator circuit \(H_\Xi = H_{\mathrm{osc}} - J\cos\Xi\) studied in Ref.~\cite{masuki2022}, the ordered infrared mobility vanishes if and only if \(\alpha > 1\) for every positive finite \(r = E_J / (4 E_C) > 0\); neither transmon-regime nor reentrant zero-mobility phases occur for \(\alpha < 1\) at any positive finite \(E_J/E_C\) (Theorem~\ref{thm:circuits-classify}). For \(H_\Xi\) in the open phases \(\alpha \ne 1\), taking the ground state before \(N \to \infty\) (with \(s \downarrow 0\) last) yields the identical limit. At the benchmark point~\cite{masuki2023} (\(\alpha = 1/2\), \(r = 1\), \(\Ech / \Omega = 1/100\)), both full-cosine circuits give mobility \(1\) while replacing \(-J\cos\Xi\) by \(J\Xi^2/2\) in \(H_\Xi\) gives mobility \(0\) (Theorem~\ref{thm:reference-point}). We also characterize four effects relevant to interpreting finite-bandwidth calculations and infrared mobility (Theorem~\ref{thm:artifacts}).
  \item \emph{Four-regime static threshold hierarchy and infrared scaling (Section~\ref{sec:staticband}).} Static junction stiffness \(K = \lim_{s \downarrow 0} s Y_J(s)\) and capacitance \(C = \lim_{s \downarrow 0} Y_J(s)/s\) partition the phase diagram at \(\alpha = 2/3, 1, 3/2\), including the intermediate superconducting regime \(1 < \alpha \le 3/2\) in which \(Z \to 0\) and phase fluctuations remain bounded yet \(K = 0\) (Theorems~\ref{thm:static-hierarchy} and~\ref{thm:static-separation}). Throughout \(\alpha \ne 1\), the exact infrared logarithmic exponent equals \(\min(2\kappa - 2, 1)\), localized displacements saturate at rate \(O((1+t)^{-\delta})\), and dual displacements grow logarithmically with exact coefficients \(4/\alpha\) and \(\alpha/\pi^2\) (Theorem~\ref{thm:ir-exponent}).
  \item \emph{Analytic response and bare spectral structure (Section~\ref{sec:staticband}).} Positive-real analytic continuation onto the open right half-plane yields interior absolute continuity on \((0, \Omega)\), reflection passivity and small-half-disc asymptotics across all \(\alpha > 0\), and for \(\alpha \ne 1\) quantitative \(O(r^\delta)\) window averages on \((0, r]\) of squared complex errors and mean absolute real-part error together with angular limits (Theorem~\ref{thm:real-windows}), alongside coexistence of compact cosine long-range order and lifted-phase divergence for all \(\alpha \le 1\) (Proposition~\ref{prop:contact-compact}) and exact Stieltjes reconstruction of the bare velocity measure including its unique isolated atom at \(\omega_* > \Omega\) (Theorem~\ref{thm:bare-measure}).
  \item \emph{Universality across general positive harmonic baths (Section~\ref{sec:baths}).} For every \(\alpha \ne 1\) and every finite-bath-approximable positive harmonic bath with Ohmic slope \(K(s)/s \to g\) and high-frequency mass normalization \(K(s)/s^2 \to M\), every zero-temperature subsequential limit, positive low-frequency Matsubara sequence, and joint sequence (\(\beta_i \to \infty\), \(s_i \downarrow 0\), \(\beta_i s_i \ge c > 0\) eventually) converges to \(1\) (\(\alpha < 1\)) and \(0\) (\(\alpha > 1\)), explicitly covering sharp-cutoff, lumped \(LC\)-chain, Drude--Lorentz, and flat-spring environments; moreover, for measurable bath kernels in this class obeying a global quadratic remainder bound \(\abs{K(s) - g s} \le C s^2\), a unique zero-temperature limit at every \(s > 0\) with strictly intermediate mobility \(\mu \in (0, 1)\) also holds at \(\alpha = 1\) (Theorem~\ref{thm:general-baths}, Corollary~\ref{cor:general-critical}, and Proposition~\ref{prop:micro-baths}).
\end{enumerate}

\subsection{Relation to contemporaneous and prior work}\label{subsec:intro-related}

It is important to situate our results alongside the contemporaneous preprint of Wen~\cite{wen2027}, who studied the infrared reflection of a weak microwave voltage packet (of fixed relative half-width \(0 < \epsilon < 1/2\) and bounded rescaled spectral density) from a Josephson junction terminating a lossless, finite-bandwidth \(LC\) transmission line in its zero-offset ground state. Taking the infinite-line limit before lowering the carrier frequency, that analysis shows that the reflected wave packet converges in relative energy norm to an open circuit for \(R > R_Q\) and a short circuit for \(R < R_Q\) for every fixed positive finite \(E_J\) and \(C_J\), and proves at \(R = R_Q\) that survival of both whole-period phase fluctuations and Cooper-pair transfers keeps the limit superior of the magnitude of the in-mode return amplitude strictly below unity. It also establishes the two noncritical positive-axis impedance limits (extending the noncritical positive-axis comparison to certain other passive harmonic transmission lines in its Supplement) and strict two-sided bounds \(0 < p_v \le \liminf_{s \downarrow 0} Z(s)/R_Q \le \limsup_{s \downarrow 0} Z(s)/R_Q \le 1 - p_t < 1\) on the critical normalized impedance (leaving existence of its critical limit open), alongside analyses of complementary noise weights, finite-length charge variance, quench overlaps, thermal well parity, and sufficient exponential crossover-frequency windows.

Developed independently (our proofs assume no result from Ref.~\cite{wen2027}), our work addresses a complementary mathematical-physics framework with five distinct contributions: (i)~\emph{positive-temperature microscopic Kubo framework and arbitrary gate charge}: our analysis begins from self-adjoint finite-bath Hamiltonians and full positive-temperature KMS/Kubo terminal responses along arbitrary real gate-charge sequences \(q(\ell)\), proving gate-independent continuum bath convergence, vanishing isothermal gate curvature, unique zero-temperature cooling at every \(s > 0\), and joint \(\beta_i s_i \ge c > 0\) convergence; (ii)~\emph{existence, uniqueness, and variational characterization of the critical mobility}: for our ordered thermal response at \(\alpha = 1\), we prove existence and uniqueness of the critical mobility \(\mu^* = 1 - Q \in (0, 1)\) and of the zero-temperature limit at every \(s > 0\) via stationary ergodic laws of an auxiliary source field and weighted orthogonal-complement duality, together with the exact critical admittances and complementary logarithmic displacement slopes \(4\mu^*\) and \(Q/\pi^2\) (because the two works adopt different limit orders, our thermal result is complementary to and does not settle the ground-state-first critical scattering limit of Ref.~\cite{wen2027}); (iii)~\emph{exact analysis of two finite-bandwidth circuit models and limit-order mechanisms}: we establish the infrared phase classification directly for both the integer-mode charging circuit \(H_{(1)}\) and the zero-angle displaced-oscillator circuit \(H_\Xi\)~\cite{masuki2022,masuki2023} (including ground-state-first commutation in the oscillator open phases, the cosine-versus-harmonic contrast at \(\alpha = 1/2\), and four finite-bandwidth and limit-order mechanisms); (iv)~\emph{static threshold hierarchy, infrared scaling, real-frequency windows, and general bath universality}: we establish the four-regime static \((K, C)\) hierarchy at \(\alpha = 2/3, 1, 3/2\) (including the zero-stiffness superconducting window \(1 < \alpha \le 3/2\)), the exact infrared logarithmic exponent \(\min(2\kappa - 2, 1)\), quantitative \(O(r^\delta)\) real-frequency window bounds, the unique exterior bound-state atom of the bare sharp-cutoff velocity spectrum, and universality across four classes of general positive harmonic baths (including critical cooling under a quadratic Ohmic remainder); and (v)~\emph{first-principles Lean~4.36.0 formalization}: every theorem in Sections~\ref{sec:model}--\ref{sec:baths} is formalized from first principles in Lean~4.36.0~\cite{lean4,mathlib} and verified by both Lean's default kernel and an independent external checker across 3,100 specifications (one root specification and 3,099 modular profiles; Appendix~\ref{app:verification}). We also note that the microscopic elimination of harmonic baths and the treatment of their counterterms were used in a different many-body setting (two-species lattice bosons with difference-density dissipation) in Ref.~\cite{misaki2026ohmic}, whereas the present work is entirely self-contained and uses no formal results from that earlier physics work.

\section{Microscopic Circuit Models and Terminal Response}\label{sec:model}

\subsection{Finite-bandwidth Hamiltonian and gauge translation}\label{subsec:model-ham}

We work in frequency units (\(\hbar = 1\)) and fix arbitrary positive finite circuit parameters
\begin{equation}\label{eq:model-params}
  E_J > 0, \qquad E_C > 0, \qquad \Omega > 0, \qquad \alpha > 0,
\end{equation}
representing the Josephson energy, the charging-energy scale \(E_C = e^2/(2C_J)\), the physical ultraviolet bandwidth of the dissipative environment, and the dimensionless shunt conductance \(\alpha = R_Q / R\) in units of the superconducting resistance quantum \(R_Q = h/(4e^2)\). Define the bare phase mass, the Cooper-pair charging coefficient \(\Ech = 4E_C\) of Ref.~\cite{masuki2022}, the Ohmic friction parameter, the \(RC\) relaxation frequency, and the dimensionless bandwidth ratio by
\begin{equation}\label{eq:model-derived}
  M = \frac{1}{8 E_C} = \frac{1}{2\Ech}, \qquad
  \Ech = 4 E_C, \qquad
  g = \frac{\alpha}{2\pi}, \qquad
  \omega_R = \frac{g}{M} = \frac{\alpha\Ech}{\pi}, \qquad
  \nu = \frac{\Omega}{\omega_R}.
\end{equation}
Note that \(E_J / \Ech = E_J / (4 E_C)\), so large transmon ratios \(E_J / E_C \gg 1\) are covered on the same footing as the charging regime \(E_J / E_C \ll 1\).

A finite harmonic bath of \(N\) modes is specified by positive frequencies \(u_j > 0\) and spring constants \(c_j > 0\) (\(1 \le j \le N\)), with mode masses \(m_j = c_j / u_j^2\). The floating-junction Caldeira--Leggett symbol~\cite{caldeira1983} with junction phase \(\varphi\), conjugate momentum \(P_\varphi\), and bath coordinates \((x_j, P_j)\) is
\begin{equation}\label{eq:floating}
  H_{\mathrm{float}}(\varphi, P_\varphi; x, P)
  = \frac{P_\varphi^2}{2M}
  + \sum_{j=1}^N \left(\frac{P_j^2}{2 m_j} + \frac{c_j}{2}(x_j - \varphi)^2\right)
  - E_J \cos\varphi.
\end{equation}
Applying the simultaneous coordinate translation \(y_j = x_j - \varphi\) and momentum shift \(P_\varphi = n - q - a - \sum_{j=1}^N P_j\), where \(n \in \Z\) is the integer Cooper-pair charge on the compact phase circle \(\theta \in \R / 2\pi\Z\), \(q \in \R\) is an arbitrary gate charge offset, and \(a \in \R\) is a terminal momentum source, maps~\eqref{eq:floating} identically onto the compact-fibre Hamiltonian symbol
\begin{equation}\label{eq:fibre}
  H_{\mathrm{fib}}(n, q, a, \theta; y, P)
  = \frac{1}{2M}\!\left(n - q - a - \sum_{j=1}^N P_j\right)^2
  + \sum_{j=1}^N \left(\frac{P_j^2}{2 m_j} + \frac{c_j}{2} y_j^2\right)
  - E_J \cos\theta.
\end{equation}
The symbol~\eqref{eq:fibre} is invariant under simultaneous unit shifts \((n, q) \mapsto (n + 1, q + 1)\) and under \(\theta \mapsto \theta + 2\pi\). Differentiating with respect to the terminal source \(a\) produces the junction phase velocity
\begin{equation}\label{eq:velocity-vertex}
  v_\varphi = -\frac{\partial H_{\mathrm{fib}}}{\partial a}
  = \frac{1}{M}\!\left(n - q - a - \sum_{j=1}^N P_j\right),
  \qquad
  -\frac{\partial v_\varphi}{\partial a} = \frac{1}{M},
\end{equation}
yielding the diamagnetic contact term \(1/M\). Differentiating the Josephson potential \(U(\theta, A) = -E_J \cos(\theta - A)\) with respect to an internal phase source \(A\) separately produces the Josephson current \(I_J = -\partial_A U(\theta, A) = E_J \sin(\theta - A)\) and the Josephson contact term \(\partial_A^2 U(\theta, A) = E_J \cos(\theta - A)\). Keeping these two couplings distinct is essential: the terminal impedance probes the total circuit response across the parallel junction--shunt port, whereas the phase source isolates the bare Josephson element.

For the primary open-end sharp-cutoff bath of acoustic length \(\ell > 0\), the mode spacing is \(\pi/\ell\), the mode count is \(N_\ell = \lceil \Omega\ell/\pi - 1/2 \rceil_+\) (using the open upper endpoint so that every mode strictly satisfies \((j + 1/2)\pi/\ell < \Omega\)), and the bath parameters are
\begin{equation}\label{eq:sharp-bath}
  u_j = \left(j + \frac{1}{2}\right)\frac{\pi}{\ell}, \qquad
  c_j = \frac{2g}{\ell}, \qquad
  j = 0, 1, \dots, N_\ell - 1.
\end{equation}
Gaussian elimination of any valid finite bath \(B = (u_j, c_j)_{j=1}^N\) at Euclidean frequency \(s \ge 0\) yields the finite-bath inertia and precision kernel
\begin{equation}\label{eq:finite-K}
  D_B(s) = M + \sum_{j=1}^N \frac{c_j}{s^2 + u_j^2}, \qquad
  D_B(0) = M + \sum_{j=1}^N m_j, \qquad
  K_B(s) = s^2 D_B(s) = M s^2 + \sum_{j=1}^N \frac{c_j s^2}{s^2 + u_j^2}.
\end{equation}
For the sharp-cutoff bath~\eqref{eq:sharp-bath}, midpoint summation including the incomplete boundary cell obeys the uniform bound
\begin{equation}\label{eq:sharp-kernel}
  \abs{K_\ell(s) - K(s)} \le \frac{3g}{\ell} \qquad (\ell > 0,\ s > 0),
  \qquad
  K(s) = M s^2 + \frac{2g}{\pi}\, s \arctan\!\left(\frac{\Omega}{s}\right),
\end{equation}
which exhibits exact Ohmic infrared scaling with quadratic remainder:
\begin{equation}\label{eq:kernel-ohmic}
  \abs{K(s) - g s} \le \left(M + \frac{2g}{\pi\Omega}\right) s^2 \qquad (s > 0),
  \qquad
  \lim_{s \downarrow 0} \frac{K(s)}{s} = g,
  \qquad
  \lim_{\ell \to \infty} D_\ell(0) = +\infty.
\end{equation}

\subsection{Terminal response and neutral gas duality}\label{subsec:model-response}

At every finite bath length \(\ell > 0\), inverse temperature \(\beta > 0\), and real gate charge \(q \in \R\), the fibre Hamiltonian~\eqref{eq:fibre} (at \(a = 0\)) defines a self-adjoint operator \(H_{\ell, q}\) on \(\ell^2(\Z; L^2(\R^{N_\ell}))\) possessing a complete orthonormal eigenbasis \(\{\psi_j\}_{j \ge 0}\) with real eigenvalues \(\{E_j\}_{j \ge 0}\) and strictly positive partition sum \(Z_{\ell,\beta}(q) = \sum_j \ee^{-\beta E_j} < \infty\). Writing \(\bar{v} = Z_{\ell,\beta}(q)^{-1} \sum_j \ee^{-\beta E_j} \langle\psi_j, v_\varphi \psi_j\rangle\) for the thermal mean velocity and \(\tilde{v} = v_\varphi - \bar{v}\) for the centered velocity operator, the finite-bath Kubo terminal response on the positive Laplace axis \(s > 0\) is
\begin{equation}\label{eq:kubo-response}
  \mathcal{P}_{\ell,\beta,q}(s)
  = g Z_{\ell,\beta,q}(s)
  = g \left(\frac{d_{\ell,\beta}(q)}{s} + \int_{[0,\infty)} \frac{s}{s^2 + u^2}\, \dd\rho_{\ell,\beta,q}(u)\right),
\end{equation}
where \(\rho_{\ell,\beta,q}\) is a finite nonnegative spectral measure on \([0, \infty)\) determined by the thermal transition weights of \(\tilde{v}\) (with \(\rho_{\ell,\beta,q}((-\infty, 0)) = 0\), and including zero-gap diagonal weights at \(u = 0\) so that the total \(1/s\) pole coefficient of physical \(Z_{\ell,\beta,q}\) is \(d_{\ell,\beta}(q) + \rho_{\ell,\beta,q}(\{0\})\)), and the explicit isothermal curvature term \(d_{\ell,\beta}(q)\) obeys the exact mass balance and gate-curvature identity
\begin{equation}\label{eq:gate-curvature}
  d_{\ell,\beta}(q) + \rho_{\ell,\beta,q}([0,\infty)) = \frac{1}{M}, \qquad
  d_{\ell,\beta}(q) = \frac{1}{M} - \chi_{vv}^{(\ell,\beta,q)}(0) = \frac{\partial^2 f_{\ell,\beta}(q)}{\partial q^2},
\end{equation}
where \(f_{\ell,\beta}(q) = -\beta^{-1} \log Z_{\ell,\beta}(q)\) is the gate free energy. No sign assumption is imposed on \(d_{\ell,\beta}(q)\) at finite \(\ell\), so this explicit curvature term must be retained before taking the bath limit.

Because \(D_\ell(0) \to \infty\) as \(\ell \to \infty\), Poisson summation over the integer charge winding number suppresses all nonzero winding terms uniformly over all \(q \in \R\). Normalizing the interacting partition sum by the gate-averaged free one-period heat trace \(C_{\ell,\beta} = \int_0^1 Z_{\ell,\beta}^{\mathrm{free}}(q)\,\dd q\) eliminates the bath zero-point divergence (at finite \(\ell\), each neutral history retains the additional Poisson charge-sum factor) and, after sending \(\ell \to \infty\), expresses the continuum-bath response at nonzero Matsubara frequencies \(s_n = 2\pi n / \beta\) (\(n \ge 1\)) directly via a neutral Coulomb gas of charge jumps \(j_i \in \{\pm 1\}\) of either sign subject to total neutrality \(\sum_{i=1}^k j_i = 0\) at times \(t_i \in [0, 1]\) (rescaled by \(\beta\)):
\begin{equation}\label{eq:neutral-gas}
  \Xi_\beta[K]
  = \sum_{k=0}^\infty \frac{(\beta E_J / 2)^k}{k!} \sum_{\substack{j \in \{\pm 1\}^k \\ \sum j_i = 0}}
    \int_{[0,1]^k} \exp\!\left(-\sum_{m=1}^\infty \frac{\abs{\sum_{i=1}^k j_i \ee^{2\pi\ii m t_i}}^2}{\beta K(s_m)}\right) \dd t.
\end{equation}
Writing \(F_\beta(s_n) = \langle \beta^{-1} \abs{\sum_i j_i \ee^{2\pi\ii n t_i}}^2 \rangle_{\Xi_\beta[K]}\) for the second moment of the jump Fourier amplitude at \(s_n = 2\pi n / \beta\) (\(n \ge 1\)), the continuum-bath terminal mobility at every nonzero Matsubara frequency satisfies the exact decomposition
\begin{equation}\label{eq:port-identity}
  \mathcal{P}_\beta(s_n)
  = \frac{g s_n}{K(s_n)}\left(1 - \frac{F_\beta(s_n)}{K(s_n)}\right),
  \qquad
  0 \le F_\beta(s_n) \le \min\bigl(K(s_n), E_J\bigr),
\end{equation}
and hence \(0 \le \mathcal{P}_\beta(s_n) \le g s_n / K(s_n)\). Equivalently, via Hubbard--Stratonovich duality on the compact phase circle plus real Gaussian Matsubara modes, \(F_\beta(s_n)\) is the Josephson contact term minus the Euclidean current-current Kubo correlator, equivalently the negative logarithmic curvature summed over the cosine and sine source quadratures and divided by \(\beta\).

We work with the physically ordered continuum-bath limit: first send the bath length \(\ell \to \infty\) at fixed \(\beta > 0\) and \(s > 0\) (for arbitrary gate sequences \(q(\ell)\)) to obtain the gate-independent thermal response \(W_\beta(s)\), then cool \(\beta \to \infty\) at fixed \(s > 0\) to obtain \(V(s)\), and finally send the Laplace frequency \(s \downarrow 0\):
\begin{equation}\label{eq:ordered-limit}
  \mu = \lim_{s \downarrow 0} \lim_{\beta \to \infty} \lim_{\ell \to \infty} \mathcal{P}_{\ell,\beta,q(\ell)}(s).
\end{equation}
Alongside~\eqref{eq:ordered-limit}, we track all low-frequency nonzero Matsubara sequences (\(\beta_i \to \infty\), \(n_i \ge 1\), \(s_i = 2\pi n_i/\beta_i \to 0\), with \(n_i\) arbitrary and not required to be bounded or monotone) as well as all joint thermal-frequency sequences satisfying \(\beta_i \to \infty\), \(s_i \downarrow 0\), and \(\beta_i s_i \ge c > 0\) eventually for some fixed constant \(c > 0\).

\subsection{Main theorem: unconditional sharp-cutoff phase diagram}\label{subsec:model-main}

Our central theorem establishes the infrared phase diagram of the sharp-cutoff RSJJ in the stated order of limits across all positive finite parameters.

\begin{theorem}[Unconditional sharp-cutoff Schmid--Bulgadaev transition]\label{thm:main-transition}
Fix arbitrary positive finite circuit parameters \((E_J, E_C, \Omega, \alpha)\). Then:
\begin{enumerate}
  \item \emph{Microscopic cutoff removal and operator realization.} For every valid finite bath \(B\), inverse temperature \(\beta > 0\), real gate \(q \in \R\), and fixed nonzero Matsubara index \(n \ge 1\), simultaneous removal of the charge-and-order cutoff \(\abs{n_{\mathrm{ch}}} + k \le L\), Fourier-mode cutoff, and time-mesh cutoff converges to the finite-bath path-integral partition series and terminal response at \(s_n = 2\pi n / \beta\). For the sharp-cutoff bath~\eqref{eq:sharp-bath}, the self-adjoint fibre Hamiltonian \(H_{\ell,q}\) realizes the Kubo spectral representation~\eqref{eq:kubo-response}--\eqref{eq:gate-curvature} at every \(\ell, \beta > 0\) and \(q \in \R\), and its partition sum divided by the gate-averaged free one-period heat trace equals the exact finite-bath charge-gas series.
  \item \emph{Gate-independent continuum bath limit and vanishing curvature.} At every fixed \(\beta > 0\) and for every sequence of gate charges \(q(\ell) \in \R\), the isothermal gate curvature satisfies \(\lim_{\ell \to \infty} \partial_q^2 f_{\ell,\beta}(q(\ell)) = 0\), and the normalized terminal mobility converges pointwise for every \(s > 0\) to a unique gate-independent function \(W_\beta(s)\) agreeing with \(\mathcal{P}_\beta(s_n)\) at every nonzero Matsubara frequency \(s_n = 2\pi n/\beta\) (\(n \ge 1\)).
  \item \emph{Unique zero-temperature limit.} For every \(s > 0\), the zero-temperature limit \(V(s) = \lim_{\beta \to \infty} W_\beta(s)\) exists, agrees with the limit of \(\mathcal{P}_{\beta_i}(s_{n_i})\) along every interior Matsubara sequence \(\beta_i \to \infty\) with \(2\pi n_i / \beta_i \to s\), and coincides on \((0, \infty)\) with every subsequential zero-temperature limit curve of \(\{W_\beta\}\).
  \item \emph{Exact three-regime phase diagram.} There exists a unique infrared mobility \(\mu \in [0, 1]\) such that \(\lim_{s \downarrow 0} V(s) = \mu\), and the identical limit \(\mu\) holds along every nonzero low-frequency Matsubara sequence (\(\beta_i \to \infty\), \(n_i \ge 1\), \(2\pi n_i / \beta_i \to 0\)) and every joint sequence \(\beta_i \to \infty\), \(s_i \downarrow 0\) with \(\beta_i s_i \ge c > 0\) eventually for some \(c > 0\). Moreover:
  \begin{equation}\label{eq:main-trichotomy}
    \mu =
    \begin{cases}
      1, & 0 < \alpha < 1 \quad \text{\emph{(insulating / open-circuit phase)}}, \\
      \mu^* = 1 - Q \in (0, 1), & \alpha = 1 \quad \text{\emph{(unique intermediate critical phase)}}, \\
      0, & \alpha > 1 \quad \text{\emph{(superconducting / short-circuit phase)}},
    \end{cases}
  \end{equation}
  where at \(\alpha = 1\) the critical suppression parameter \(Q \in (0, 1)\) is uniquely determined by the zero-temperature cooling limit and obeys the variational duality of Theorem~\ref{thm:critical}.
\end{enumerate}
\end{theorem}

Because Theorem~\ref{thm:main-transition} quantifies over every positive finite \(E_J > 0\) and \(E_C > 0\) at fixed \(\Omega > 0\), the critical line stays strictly vertical at \(\alpha = 1\) throughout the entire \((\alpha, E_J/E_C)\) plane: for every positive finite ratio \(E_J / E_C\), the asymptotic infrared mobility equals \(1\) throughout \(0 < \alpha < 1\), excluding both transmon-regime and reentrant zero-mobility phases below \(\alpha = 1\).

\section{Unconditional Phase Diagram and Critical Mobility}\label{sec:phasediagram}

This section outlines the three structural pillars establishing Theorem~\ref{thm:main-transition}: the positive-temperature spectral reconstruction from the microscopic Hamiltonian, multiscale screening in the open phases \(\alpha \ne 1\), and ergodic stationary equilibrium measures with weighted orthogonal-complement duality at the critical point \(\alpha = 1\).

\subsection{Discrete-time spectral positivity and continuum reconstruction}\label{subsec:phase-micro}

To bridge the microscopic Hamiltonian~\eqref{eq:fibre} to the positive real Laplace axis \(s > 0\) without assuming analytic continuation or a finite-bath ground-state gap, we discretize the imaginary-time circle \([0, \beta)\) into \(P \ge 1\) equal steps \(\delta = \beta / P\) with discrete Matsubara dispersion \(\omega_{P,n} = (2/\delta)\sin(\pi n / P)\). On a finite quadrature of charge and bath-momentum configurations with amplitudes \(w_a \ge 0\) (at least one strictly positive), the primitive symmetric transfer matrix \(T_\delta\) combines diagonal endpoint weights \(w_a \exp(-\delta H_{\mathrm{kin}}/2)\) (so each link carries the factor \(w_a w_b\)) with nearest-neighbor integer charge hops of amplitude \(\delta E_J / 2\) and Gaussian bath-momentum transitions \(\exp(-\sum_j (P_j - P'_j)^2 / (2\delta c_j))\).

\begin{proposition}[Transfer positivity and Matsubara interpolation]\label{prop:micro-spectral}
Fix any valid finite bath \(B\), inverse temperature \(\beta > 0\), and real gate \(q \in \R\).
\begin{enumerate}
  \item Whenever \(P \ge 1\), \(\delta E_J = (\beta / P) E_J \le 1\), and the finite quadrature has \(w_a \ge 0\) with at least one \(w_a > 0\), the symmetric link matrix \(T_\delta\) is positive semidefinite, its \(P\)-step trace is strictly positive, and the normalized cyclic velocity correlator on the discrete time circle admits a finite nonnegative spectral measure \(\mu_{P}\) on \([0, 1]\) (compactified via \(x = u^2/(1+u^2)\)) whose total mass equals the zero-mode weight and which reproduces every nonzero discrete mode \(1 \le n < P\) at frequency \(\omega_{P,n}\).
  \item Integrating out the discrete bath-momentum paths yields an exact reduced charge-path action and velocity insertion at every mode. Removing the charge wall \(L \to \infty\) and time-mesh refinement \(P \to \infty\) jointly recovers the continuous-time finite-bath partition sum (after the free zero-mode factor \(\sqrt{\beta / (2\pi D_B(0))}\)) and, for each fixed nonzero mode \(n \ge 1\), the Matsubara velocity deficit \(1/M - s_n \mathcal{P}_{B,\beta,q}(s_n)/g\).
  \item Because the finite-bath velocity deficit vanishes as \(n \to \infty\), no spectral mass can escape to infinity in the weak limit of \(\mu_P\). For the sharp-cutoff bath, this yields a unique finite-bath spectral response~\eqref{eq:kubo-response} on \(s > 0\), which satisfies the monotone bound \(s Z(s) \le t Z(t) \le 1/M\) (equivalently \(s \mathcal{P}(s) \le t \mathcal{P}(t) \le g/M\)) for \(0 < s \le t\) and is uniquely determined by its values on \(\{s_n\}_{n \ge 1}\).
  \item Sending \(\ell \to \infty\) at fixed \(\beta > 0\) eliminates the gate dependence uniformly across all \(q(\ell) \in \R\) via Poisson winding summation, producing a single continuum-bath function \(W_\beta(s)\) on \((0, \infty)\) with vanishing isothermal gate curvature \(\partial_q^2 f_{\ell,\beta}(q(\ell)) \to 0\).
\end{enumerate}
\end{proposition}

Crucially, the Matsubara uniqueness and completeness step requires no uniform bound on the total spectral mass prior to taking the limit, because the explicit curvature term \(d_{\ell,\beta}(q)/s\) is canceled out in the deficit observable \(1/M - s Z(s) = 1/M - s\mathcal{P}(s)/g = \int_{[0,\infty)} u^2/(s^2 + u^2)\,\dd\rho(u)\). Once \(W_\beta(s)\) is constructed on \((0, \infty)\), a common limit \(\mathcal{P}_{\beta_i}(s_{n_i}) \to V(s)\) along every sequence \(\beta_i \to \infty\), \(2\pi n_i / \beta_i \to s > 0\) automatically transfers to the ordinary fixed-frequency cooling limit \(\lim_{\beta \to \infty} W_\beta(s) = V(s)\), and a common low-mode limit along \(2\pi n_i / \beta_i \to 0\) automatically transfers to \(\lim_{s \downarrow 0} V(s) = \mu\).

\subsection{Multiscale screening in the insulating and superconducting phases}\label{subsec:phase-open}

In the open regimes \(\alpha < 1\) and \(\alpha > 1\), the neutral Coulomb gas~\eqref{eq:neutral-gas} and its dual lifted-phase representation obey dual logarithmic interactions with effective stiffness parameter
\begin{equation}\label{eq:kappa-def}
  \kappa =
  \begin{cases}
    \alpha, & \alpha > 1, \\
    1/\alpha, & 0 < \alpha < 1,
  \end{cases}
  \qquad \text{so that } \kappa > 1 \text{ whenever } \alpha \ne 1.
\end{equation}
For \(0 < \alpha < 1\), charge jumps interact via a logarithmic attraction of strength \(\propto 1/\alpha > 1\), binding opposite-sign jumps into neutral dipoles on all infrared scales and screening the Josephson slope \(T(s) = (K(s)/s)(1 - K(s)\mathcal{P}(s)/(g s))\) (equal to \(F_\beta(s_n)/s_n\) on the thermal Matsubara grid and to \(F_0(s)\) after cooling) to \(0\); by~\eqref{eq:port-identity} and \(K(s)/s \to g\), this drives the normalized mobility \(g Z\) to \(1\). For \(\alpha > 1\), the dual phase variable is localized by the cosine potential against the logarithmic bath precision \(\propto \alpha > 1\), forcing the scaled phase covariance \(g s C_\varphi(s) = g Z(s)\) to \(0\) while \(T(s) \to g\) along the stated infrared limits (whereas the unscaled cooled phase covariance \(C_\varphi(s) = V(s)/(g s)\) diverges for \(1 < \alpha \le 3/2\) and approaches \(1/K > 0\) for \(\alpha > 3/2\), as proved in Section~\ref{sec:staticband}).

The proof derives all-coupling multiscale screening inequalities directly on the thermal circle:
\begin{itemize}
  \item \emph{Neumann interval comparison and common-source representation.} Splitting the thermal circle into equal or unequal subintervals with free (Neumann) boundary conditions yields positive-semidefinite precision comparisons against the periodic logarithmic kernel. Introducing a common real linear source places integer-height distributions and phase-increment variables under a single Gaussian-mixture representation in which total charge neutrality is exact.
  \item \emph{Dyadic tree detection and strong induction.} To control large charge or phase excursions at arbitrary \(E_J / E_C\), nested dyadic partitions isolate any interval whose block average differs significantly from an adjacent dyadic sibling interval. Combining a local plateau energy cost with simultaneous detection bounds yields first decay of \(\E[1 - \cos(2\pi \bar{h})]\) (for the block-averaged height \(\bar{h}\)) proved by strong induction across open exponents \(0 < \delta < \min(1, \kappa - 1)\), which is then upgraded via two-stage pair and unit-charge estimates to the full sharp open range \(0 < \delta \le 1\) with \(\delta < 2\kappa - 2\).
  \item \emph{Zero-temperature uniqueness via bridge comparison.} To upgrade subsequential zero-temperature limits to a unique ordinary limit \(V(s) = \lim_{\beta \to \infty} W_\beta(s)\) at every fixed \(s > 0\), the interacting loop measure on circles of different lengths is compared by cutting and reconnecting bounded integer-walk bridges (for \(\alpha < 1\)) or pinned phase-heat bridges (for \(\alpha > 1\)), establishing uniform positive-probability comparisons between exchanged interior-window events and eliminating any possibility of oscillatory cooling behavior.
\end{itemize}
This strategy operates for each fixed choice of positive finite \(E_J > 0\) and \(E_C > 0\): arbitrarily large finite ratios \(E_J / E_C\) are admissible without altering the infrared limit \(\mu = 1\) for \(\alpha < 1\) or \(\mu = 0\) for \(\alpha > 1\).

\subsection{Critical point: ergodic stationary equilibrium laws and variational duality}\label{subsec:phase-critical}

At the self-dual critical coupling \(\alpha = 1\) (\(g = 1/(2\pi)\)), both the charge-jump gas and the dual phase-slip gas are marginal (\(\kappa = 1\)), so neither screening argument drives the mobility to \(0\) or \(1\). Instead, for each fixed model \((E_J, E_C, \Omega)\), the infrared mobility stabilizes at a unique strictly intermediate value \(\mu^* = 1 - Q \in (0, 1)\). Establishing both the \emph{existence} of the zero-temperature limit at every \(s > 0\) and the \emph{strict bounds} \(0 < \mu^* < 1\) at arbitrary finite \(E_J / E_C\) without invoking integrability or conformal field theory is the deepest technical component of the proof.

\begin{theorem}[Critical mobility from stationary equilibrium laws]\label{thm:critical}
Fix positive finite \((E_J, E_C, \Omega)\) and set \(\alpha = 1\).
\begin{enumerate}
  \item \emph{Existence and uniqueness of the critical suppression parameter.} There exists a unique real number \(Q \in (0, 1)\) such that the zero-temperature limit \(V(s) = \lim_{\beta \to \infty} W_\beta(s)\) exists uniquely for all \(s > 0\), coincides with every subsequential zero-temperature limit curve, and satisfies
  \begin{equation}\label{eq:crit-limits}
    \lim_{s \downarrow 0} V(s) = \mu^* = 1 - Q \in (0, 1), \qquad
    \lim_{\beta \to \infty} \beta F_\beta\!\left(\frac{2\pi}{\beta}\right) = Q,
  \end{equation}
  together with identical convergence to \(\mu^*\) along all positive low-frequency Matsubara sequences (\(\beta_i \to \infty\), \(n_i \ge 1\), \(2\pi n_i/\beta_i \to 0\)) and all joint sequences (\(\beta_i \to \infty\), \(s_i \downarrow 0\), with \(\beta_i s_i \ge c > 0\) eventually).
  \item \emph{Stationary ergodic source-field measures and orthogonal-complement duality.} Set \(a_{\max} = 1/1113600 = \min\{2^{-8}, (8 \cdot 928 \sum_{n \ge 1} n^4 2^{-n})^{-1}\}\). There exists a model-dependent angular threshold \(\delta > 0\) satisfying \(\delta \le 1/18560\) and \(2\delta \le a_{\max}\) such that for every auxiliary angular parameter \(a \in (0, \delta]\) (partitioning the thermal circle into \(b = \lfloor\beta\rfloor\) blocks of physical width \(\beta/b \to 1\) while placing auxiliary points at angular offset \(a x / b\) from each block node \(2\pi j / b\)):
  \begin{enumerate}
    \item there exist fixed stability constants \(D, R, K > 0\) and an admissible ergodic shift-invariant probability measure \(\nu_a\) on \(\R^\Z\) representing the auxiliary linear-source field of the interacting circuit at parameter \(a\), constructed directly from the circuit so that along every cooling sequence with \(\lfloor\beta_i\rfloor \ge 1\) and every sequence of observation sites the circuit linear-source distributions converge against every bounded continuous cylinder observable (without assuming ergodicity or stationarity); and
    \item for every complex Hilbert space \(\mathcal{H}\) with orthonormal basis \(\{e_i\}_{i \in \Z}\), there exist an orthogonal-polynomial family \(\{L_N\}\), the half-line projection \(P e_i = \mathbf{1}_{i < 0} e_i\), approximating transfer families \(V_N(t)\), and a limiting transfer family \(W(t)\) (\(t \in [0, 1]\)) whose conjugated projections \(V_N(t) P V_N(t)^*\) and all their \(t\)-derivatives converge strongly and uniformly on \([0, 1]\) to those of \(W(t) P W(t)^*\) such that for \emph{every} admissible thermal law \(\nu_a\),
    \begin{equation}\label{eq:arc-variational}
      Q = \kappa_a^2\,\mathcal{E}_{+1}(e_0, S_0)\,\mathcal{E}_{-1}\bigl(W(1) e_{-1}, T_1\bigr),
      \qquad
      \mathcal{E}_p(v, S) = \inf_{f \in S} \int \ee^{p z_0} \norm{v - f(z)}^2\,\dd\nu_a(z),
    \end{equation}
    where \(\kappa_a = \exp\bigl[-(A_a^{(1)})_{00}/2\bigr]\) is the normalization factor of the one-cell effective quadratic-form matrix \(A_a^{(1)}\) (entering the conditional charge weight \(\exp(-\frac{1}{2} m^\top A m + z \cdot m)\)) and \(S_t, T_t\) are the variational subspaces associated with \(W(t) P W(t)^*\) and \(1 - W(t) P W(t)^*\), respectively (see Appendix~\ref{app:verification} for the corresponding formal definitions). For each \emph{fixed} \(t \in [0, 1]\), multiplying \(S_t\) by \(\ee^{+p z_0/2}\) and \(T_t\) by \(\ee^{-p z_0/2}\) (corresponding to the squared-norm weights \(\ee^{\pm p z_0}\) in~\eqref{eq:arc-variational}) produces closures in \(L^2(\nu_a; \mathcal{H})\) that are exact orthogonal complements.
  \end{enumerate}
  \item \emph{Critical admittances and logarithmic displacement growth.} At \(\alpha = 1\), writing \(Y(s) = Z(s)^{-1} = g / V(s)\) for the total admittance, \(Y_J(s) = Y(s) - K(s)/s\) for the excess Josephson admittance, and \(F_0(s) = (K(s)/s)(1 - K(s) V(s)/(g s))\) for the cooled Josephson slope, the cooled infrared limits satisfy
  \begin{equation}\label{eq:crit-admittances}
    \lim_{s \downarrow 0} \frac{Y(s)}{g} = \frac{1}{\mu^*}, \qquad
    \lim_{s \downarrow 0} \frac{Y_J(s)}{g} = \frac{1}{\mu^*} - 1, \qquad
    \lim_{s \downarrow 0} F_0(s) = g Q.
  \end{equation}
  Moreover, defining the cooled mean-square imaginary-time displacements of lifted phase and integer charge by
  \begin{equation}\label{eq:disp-def}
    \Delta_\varphi(t) = \frac{2}{\pi} \int_0^\infty (1 - \cos(st)) \frac{V(s)}{g s}\, \dd s, \qquad
    \Delta_n(t) = \frac{2}{\pi} \int_0^\infty (1 - \cos(st)) \frac{F_0(s)}{s}\, \dd s,
  \end{equation}
  for every positive time scale \(t_0 > 0\) both displacements grow logarithmically with universal complementary coefficients:
  \begin{equation}\label{eq:crit-disp}
    \lim_{t \to \infty} \frac{\Delta_\varphi(t)}{\log(t/t_0)} = 4 \mu^*, \qquad
    \lim_{t \to \infty} \frac{\Delta_n(t)}{\log(t/t_0)} = \frac{Q}{\pi^2}.
  \end{equation}
\end{enumerate}
\end{theorem}

The key conceptual step in Theorem~\ref{thm:critical}(2) is how fixed-\(t\) orthogonal-complement duality eliminates the need to solve the critical theory explicitly. For any sufficiently small auxiliary angular parameter \(a \in (0, \delta]\), partitioning the thermal circle into \(b = \lfloor\beta\rfloor\) blocks of width \(\beta/b\) and conditioning splits the block-charge statistic into a conditional mean square and a conditional variance. Mapping the neutral jump gas onto determinantal and orthogonal-polynomial weights parameterized by \(a\) produces, at each fixed \(t \in [0, 1]\), two families of variational observables \(S_t\) and \(T_t\) generated from constants and cylinder differences. Multiplying these subspaces by \(\ee^{\pm p z_0/2}\) (matching the squared-norm weights \(\ee^{\pm p z_0}\)) yields closures \(U, V \subset L^2(\nu_a; \mathcal{H})\) that are exact orthogonal complements (\(U^\perp = \overline{V}\) and \(V^\perp = \overline{U}\)), so Hilbert-space duality equates the upper and lower variational bounds at each endpoint (\(t = 0\) and \(t = 1\)). Combined with convergence of the charge-count statistics along the thermal circle, this locks every subsequential zero-temperature limit to a single value \(Q \in (0, 1)\), proving both unique zero-temperature cooling at every \(s > 0\) and the sharp strict bounds \(0 < \mu^* < 1\) for all finite \((E_J, E_C, \Omega)\).

\section{Finite-Bandwidth Circuit Models and Limit-Order Structure}\label{sec:circuits}

Recent theoretical and experimental studies of resistively shunted Josephson junctions~\cite{murani2020,masuki2022,sepulcre2023,masuki2023} highlighted how finite ultraviolet bandwidth, finite-mode discretization, and large ratios \(E_J / E_C\) shape low-frequency circuit diagnostics and motivated the question of whether transmon-regime or reentrant superconductivity can appear for \(\alpha < 1\). To clarify the exact relationship between finite-bandwidth Hamiltonians and the ordered continuum infrared limit, we analyze the two finite-bandwidth circuit models considered in Ref.~\cite{masuki2022} side by side at fixed positive finite bandwidth \(W = \Omega\), charging coefficient \(\Ech = 4 E_C = 1/(2M)\), Josephson energy \(J = E_J\), and dimensionless ratio \(r = J / \Ech = E_J / (4 E_C)\).

\subsection{Two finite-bandwidth Hamiltonians and their exact classification}\label{subsec:circuits-models}

In frequency units (\(\hbar = 1\)), the first Hamiltonian corresponds to Eqs.~(1)--(2) of Ref.~\cite{masuki2022} with \(N\) integer-spaced bath modes \(u_j = j W / N\) (\(1 \le j \le N\), acoustic length \(\ell_N = N\pi / W\)) and bath couplings \(\lambda_j = (\sqrt{\alpha}/(2\pi))\sqrt{2\pi/(u_j \ell_N)} = \sqrt{m_j u_j / 2}\), where \(c_j = 2g/\ell_N\) and \(m_j = c_j / u_j^2\). Retaining the entire charge square (including \(n_r^2\)) and allowing an arbitrary real gate charge \(q \in \R\) and velocity source \(a\), up to the common additive zero-point energy \(\frac{1}{2}\sum_{j=1}^N u_j\) retained in the oscillator-coordinate representation (which cancels from all thermal responses),
\begin{equation}\label{eq:H1}
  H_{(1)} = \Ech (n - q - a - n_r)^2 - J \cos\varphi + \sum_{j=1}^N u_j a_j^\dagger a_j,
  \qquad
  n_r = \sum_{j=1}^N \lambda_j (a_j^\dagger + a_j).
\end{equation}
Differentiating with respect to \(a\) yields the total terminal velocity \(v_\varphi = (n - q - a - n_r)/M\) and contact term \(1/M\), defining the finite-\(N\) Kubo terminal mobility \(\mathcal{P}_{(1),N,\beta}(s)\) via~\eqref{eq:kubo-response}. Although the finite-\(N\) integer-mode bath has smaller precision kernel and distinct finite-length inertia per unit length (\(D_N(0)/\ell_N \to g/3\), compared with \(g\) for the half-integer sharp-cutoff bath~\eqref{eq:sharp-bath}), both discretizations converge to the exact same continuum kernel \(K(s)\) as \(N \to \infty\), forcing their continuum-bath, cooled, and infrared responses to agree identically.

The second Hamiltonian corresponds to the zero-angle oscillator circuit of Eqs.~(S24)--(S26) in the Supplement of Ref.~\cite{masuki2022} (at commuting angle \(\theta = 0\), with no residual rotor charging term, keeping the full cosine potential, and coupling a terminal current source \(-I\Xi\)), again up to the common additive zero-point energy \(\frac{1}{2}\sum_{j=1}^N u_j\):
\begin{equation}\label{eq:HXi}
  H_\Xi(I) = \sum_{j=1}^N u_j b_j^\dagger b_j - J \cos\Xi - I \Xi,
  \qquad
  \Xi = \ii \sum_{j=1}^N \frac{g_j}{u_j}(b_j^\dagger - b_j),
\end{equation}
with linear dispersion \(u_j = j W / N\) and direct-connection couplings
\begin{equation}\label{eq:s26-couplings}
  \frac{g_j^2}{u_j} = \frac{2 W}{\alpha N}\,\frac{1}{1 + (u_j / \omega_R)^2},
  \qquad \omega_R = \frac{g}{M} = \frac{\alpha\Ech}{\pi}, \qquad \nu = \frac{W}{\omega_R}.
\end{equation}
In unit-mass oscillator coordinates, \(\Xi = \sum_{j=1}^N A_j y_j\) with \(A_j = \sqrt{2 u_j}\,g_j/u_j\). The free \(\Xi\)--\(\Xi\) Euclidean correlator \(G_N(s) = \sum_{j=1}^N (2g_j^2/u_j)/(s^2 + u_j^2)\) defines the finite-\(N\) precision (inverse covariance) \(K_N^*(s) = 1 / G_N(s)\) and converges as \(N \to \infty\) to
\begin{equation}\label{eq:G-Xi}
  G(s) = \frac{4}{\alpha} \int_0^W \frac{\dd u}{(1 + (u/\omega_R)^2)(s^2 + u^2)},
  \qquad K^*(s) = \frac{1}{G(s)},
\end{equation}
whose inverse kernel \(K^*(s)\) is Ohmic with the same slope \(\lim_{s \downarrow 0} K^*(s)/s = g\) but strictly heavier high-frequency mass \(M^* = M / [(2/\pi)\arctan\nu] > M\). At each finite \(N \ge 1\), \(H_\Xi(0)\) is self-adjoint with a complete orthonormal eigenbasis and a simple ground state \(\lvert 0 \rangle\) of energy \(E_0\), giving both the positive-temperature Lehmann mobility \(\mathcal{P}_{\Xi,N,\beta}(s)\) and the exact finite-\(N\) ground-state mobility measure
\begin{equation}\label{eq:mobility-measure}
  \mu_{j0} = \alpha \abs{\langle 0 \vert \Xi \vert j \rangle}^2,
  \quad
  \dd\mathcal{M}_N = \sum_{j > 0} (E_j - E_0)\,\mu_{j0}\,\delta_{E_j - E_0},
  \quad
  \mathcal{P}_{\Xi,N}^0(s) = \frac{1}{\pi}\int_{[0,\infty)} \frac{s\,\dd\mathcal{M}_N(u)}{s^2 + u^2}.
\end{equation}

\begin{theorem}[Exact classification of both circuits and absence of reentry]\label{thm:circuits-classify}
Fix arbitrary positive finite \((\Ech, W, \alpha, r)\) with \(J = r\Ech\), \(E_C = \Ech/4\), and \(\Omega = W\) (so \(E_J/E_C = 4r\) is arbitrary).
\begin{enumerate}
  \item \emph{Bath-first infrared limits.} Both the integer-mode charging circuit \(H_{(1)}\) (for arbitrary gate sequences \(q_N \in \R\)) and the zero-angle oscillator circuit \(H_\Xi\) possess unique ordered bath-first infrared mobilities
  \begin{equation}\label{eq:two-circuit-limits}
    \mu_{(1)} = \lim_{s \downarrow 0}\lim_{\beta \to \infty}\lim_{N \to \infty} \mathcal{P}_{(1),N,\beta}(s),
    \qquad
    \mu_\Xi = \lim_{s \downarrow 0}\lim_{\beta \to \infty}\lim_{N \to \infty} \mathcal{P}_{\Xi,N,\beta}(s),
  \end{equation}
  where \(\mu_{(1)}\) coincides identically with the sharp-cutoff limit \(\mu\) of Theorem~\ref{thm:main-transition}.
  \item \emph{Ground-state-first commutation for \(H_\Xi\) in the open phases.} Whenever \(\alpha \ne 1\), taking the ground state at fixed \(N\) before sending \(N \to \infty\) and finally \(s \downarrow 0\) produces the exact same infrared mobility:
  \begin{equation}\label{eq:ground-first}
    \lim_{s \downarrow 0} \lim_{N \to \infty} \mathcal{P}_{\Xi,N}^0(s) = \mu_\Xi \qquad (\alpha \ne 1).
  \end{equation}
  \item \emph{Phase classification and absence of zero-mobility phases below \(\alpha = 1\).} Across all three limit protocols (bath-first for \(H_{(1)}\), bath-first for \(H_\Xi\), and ground-state-first for \(H_\Xi\) at \(\alpha \ne 1\)),
  \begin{equation}\label{eq:verdict-iff}
    \alpha < 1 \iff \mu_{(1)} = \mu_\Xi = 1, \qquad
    \alpha = 1 \iff \mu_{(1)}, \mu_\Xi \in (0, 1), \qquad
    \alpha > 1 \iff \mu_{(1)} = \mu_\Xi = 0.
  \end{equation}
  In particular, no finite ratio \(r = J/\Ech\) produces a zero-mobility superconducting phase for \(\alpha < 1\); if full mobility vanishes at some \((\Ech, J, W, \alpha)\), then it vanishes at every admissible parameter point with \(\alpha' \ge \alpha\).
  \item \emph{Cumulative low-frequency spectral mass.} For the cooled spectral measures \(\rho_{(1)}\) and \(\rho_\Xi\) (bath-first) and the limiting ground-state mobility measure \(\mathcal{M}\) of \(H_\Xi\) (ground-state-first for \(\alpha \ne 1\)), the low-frequency cumulative mass recovers the exact mobility:
  \begin{equation}\label{eq:cumulative-window}
    \lim_{\varepsilon \downarrow 0} \frac{\pi g\,\rho_{(1)}([0, \varepsilon])}{2\varepsilon} = \mu_{(1)}, \qquad
    \lim_{\varepsilon \downarrow 0} \frac{\pi g\,\rho_\Xi([0, \varepsilon])}{2\varepsilon} = \mu_\Xi, \qquad
    \lim_{\varepsilon \downarrow 0} \frac{\mathcal{M}([0, \varepsilon])}{2\varepsilon} = \mu_\Xi \quad (\alpha \ne 1).
  \end{equation}
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:circuits-classify} leaves the relative values of the two critical mobilities \(\mu_{(1)}, \mu_\Xi \in (0, 1)\) at \(\alpha = 1\) open, as well as the ground-state-first limit of \(H_\Xi\) right at \(\alpha = 1\) and the ground-state-first limit of \(H_{(1)}\). Under the ordered terminal-mobility limits above, both circuits have a vertical phase boundary at \(\alpha = 1\), with neither transmon-regime nor reentrant superconductivity into \(\alpha < 1\) at any positive finite \(E_J / E_C\).

\subsection{Cosine and quadratic potentials at the benchmark point}\label{subsec:circuits-ref}

A representative benchmark parameter point examined in Ref.~\cite{masuki2023} (Fig.~1(a)) is \(\alpha = 1/2\), \(r = J/\Ech = 1\), and \(\Ech/W = 1/100\), where a quadratic (harmonic) potential replacement serves as an exactly solvable reference. The next theorem compares the ordered full-mobility limits of the full cosine potential with its quadratic replacement at that point (distinct from the finite-size single-transition observable \(\mu_{10}\) tracked in Ref.~\cite{masuki2023}).

\begin{theorem}[Benchmark mobilities: cosine versus harmonic potential]\label{thm:reference-point}
Let \((E_J, E_C, \Omega, \alpha)\) satisfy \(\alpha = 1/2\), \(E_J / (4 E_C) = 1\), and \(4 E_C / \Omega = 1/100\) (so that \(E_J / E_C = 4\), \(g = 1/(4\pi)\), and \(\nu = 200\pi\)). Then:
\begin{enumerate}
  \item For the full-cosine Hamiltonians \(H_{(1)}\) and \(H_\Xi\), all three limit orders of Theorem~\ref{thm:circuits-classify} equal \(1\), and \(H_\Xi\) admits a unique limiting ground-state mobility measure \(\mathcal{M}\) obeying \(\lim_{\varepsilon \downarrow 0} \mathcal{M}([0, \varepsilon])/(2\varepsilon) = 1\).
  \item If instead \(-J\cos\Xi\) in \(H_\Xi(I)\) is replaced by the quadratic potential \(\frac{1}{2} J \Xi^2\), then for every \(N \ge 1\), \(s > 0\), and \(I \in \R\), the driven oscillator equation \((s^2 + u_i^2) y_i + J A_i \sum_j A_j y_j = I A_i\) has a unique solution with \(\Xi = I / (K_N^*(s) + J)\). Sending \(N \to \infty\) yields the normalized mobility \(g s / (K^*(s) + J)\), which vanishes as \(s \downarrow 0\) for \emph{every} \(J > 0\) and every \(\alpha > 0\):
  \begin{equation}\label{eq:harmonic-collapse}
    \lim_{s \downarrow 0} \frac{g s}{K^*(s) + J} = 0.
  \end{equation}
\end{enumerate}
\end{theorem}

The quadratic replacement removes the \(2\pi\)-periodicity of the potential and pins the coordinate harmonically for every \(J > 0\): at this benchmark point, its ordered mobility~\eqref{eq:harmonic-collapse} is \(0\), whereas the ordered full-cosine mobility is \(1\).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.20,0.95) rectangle (7.50,5.25);

  \draw[insink,line width=1.45pt,domain=-1:3,samples=80]
    plot ({1.20 + 1.575*(\x + 1)},{0.95 + 3.74*(2/pi)*rad(atan(10^(-\x)))});

  \draw[midgray,densely dashed,line width=0.85pt,domain=0.477121:3,samples=40]
    plot ({1.20 + 1.575*(\x + 1)},{0.95 + 3.74*(2/(pi*10^(\x)))});

  \draw[midgray,densely dotted,line width=0.7pt] (2.775,0.95) -- (2.775,2.82) -- (1.20,2.82);
  \fill[insink] (2.775,2.82) circle (2.0pt);
  \node[anchor=south west,font=\scriptsize,text=subgray] at (2.86,2.88) {\(\nu = 1:\ r_\infty = \Ech/2\)};

  \draw[accentver,densely dotted,line width=0.8pt] (7.182,0.95) -- (7.182,2.10);
  \fill[accentver] (7.182,0.954) circle (2.2pt);
  \node[anchor=south east,font=\fontsize{6.5pt}{7.6pt}\selectfont,text=accentver,align=right] at (7.36,2.14)
    {Benchmark \(\nu = 200\pi\)\\[-1pt]\(r_\infty/\Ech \approx 1.01\times 10^{-3} > 0\)};

  \draw[insink,line width=1.45pt] (4.20,4.82) -- (4.70,4.82);
  \node[anchor=west,font=\scriptsize] at (4.78,4.82) {\(\frac{2}{\pi}\arctan(1/\nu)\)};
  \draw[midgray,densely dashed,line width=0.85pt] (4.20,4.36) -- (4.70,4.36);
  \node[anchor=west,font=\scriptsize] at (4.78,4.36) {Asymptote \(2/(\pi\nu)\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (1.28,5.19) {(a)};
\end{scope}

\draw[black,line width=0.7pt] (1.20,0.95) rectangle (7.50,5.25);
\foreach \L/\lbl in {-1/10^{-1}, 0/10^{0}, 1/10^{1}, 2/10^{2}, 3/10^{3}} {
  \pgfmathsetmacro{\tx}{1.20 + 1.575*(\L + 1)}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.25) -- (\tx,5.12);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\node[font=\footnotesize] at (4.35,0.18) {Bandwidth ratio \(\nu = \Omega / \omega_R\)};
\foreach \v/\lbl in {0/0, 0.25/0.25, 0.5/0.5, 0.75/0.75, 1/1} {
  \pgfmathsetmacro{\ty}{0.95 + 3.74*\v}
  \draw[black,line width=0.6pt] (1.20,\ty) -- (1.33,\ty);
  \draw[black,line width=0.6pt] (7.50,\ty) -- (7.37,\ty);
  \node[left=2pt,font=\scriptsize] at (1.20,\ty) {\(\lbl\)};
}
\node[rotate=90,font=\footnotesize] at (0.24,3.10) {Residual ratio \(r_\infty / \Ech\)};

\begin{scope}
  \clip (9.15,0.95) rectangle (15.45,5.25);

  \fill[insfill!85] (9.15,0.95) --
    plot coordinates {
      (9.150,3.155) (9.318,3.155) (9.486,3.155) (9.654,3.155) (9.822,3.155)
      (9.990,3.155) (10.158,3.155) (10.326,3.155) (10.494,3.155) (10.662,3.155)
      (10.830,3.155) (10.998,3.154) (11.166,3.153) (11.334,3.152) (11.502,3.150)
      (11.670,3.146) (11.838,3.141) (12.006,3.133) (12.174,3.121) (12.342,3.102)
      (12.510,3.073) (12.678,3.026) (12.846,2.947) (13.014,2.806) (13.182,2.521)
      (13.308,1.985) (13.350,0.950)
    } -- cycle;

  \draw[insink,line width=1.45pt] plot coordinates {
      (9.150,3.155) (9.318,3.155) (9.486,3.155) (9.654,3.155) (9.822,3.155)
      (9.990,3.155) (10.158,3.155) (10.326,3.155) (10.494,3.155) (10.662,3.155)
      (10.830,3.155) (10.998,3.154) (11.166,3.153) (11.334,3.152) (11.502,3.150)
      (11.670,3.146) (11.838,3.141) (12.006,3.133) (12.174,3.121) (12.342,3.102)
      (12.510,3.073) (12.678,3.026) (12.846,2.947) (13.014,2.806) (13.182,2.521)
      (13.308,1.985) (13.350,0.950)
    };

  \draw[midgray,densely dotted,line width=0.8pt] (13.350,0.95) -- (13.350,5.25);

  \draw[accentver,line width=1.6pt,->] (14.209,0.95) -- (14.209,4.345);
  \fill[accentver] (14.209,4.345) circle (2.2pt);

  \node[anchor=center,font=\fontsize{6.6pt}{7.8pt}\selectfont,text=insink,align=center] at (11.20,1.92)
    {Continuum band\\[-1pt]\(38.4\%\) of \(1/M\)};
  \node[anchor=south east,font=\fontsize{6.3pt}{7.4pt}\selectfont,text=accentver,align=right] at (15.40,4.48)
    {Atom \(\omega_* > \Omega\)\\[-1pt]\(61.6\%\) of \(1/M\)};
  \node[anchor=east,font=\scriptsize,text=subgray] at (13.26,3.55) {\(u = \Omega\)};

  \draw[insink,line width=1.45pt] (9.35,4.42) -- (9.80,4.42);
  \node[anchor=west,font=\scriptsize] at (9.88,4.42) {\(M\Omega\rho_0(\Omega x)\)};
  \draw[accentver,line width=1.4pt,->] (9.575,3.82) -- (9.575,4.16);
  \node[anchor=west,font=\scriptsize] at (9.88,3.99) {\(M\mu_0(\{\omega_*\})\)};

  \node[anchor=north west,font=\footnotesize\bfseries] at (9.23,5.19) {(b)};
\end{scope}

\draw[black,line width=0.7pt] (9.15,0.95) rectangle (15.45,5.25);
\foreach \u/\lbl in {0/0, 0.5/0.5, 1/1, 1.5/1.5} {
  \pgfmathsetmacro{\tx}{9.15 + 4.20*\u}
  \draw[black,line width=0.6pt] (\tx,0.95) -- (\tx,1.08);
  \draw[black,line width=0.6pt] (\tx,5.25) -- (\tx,5.12);
  \node[below=2pt,font=\scriptsize] at (\tx,0.95) {\(\lbl\)};
}
\node[font=\footnotesize] at (12.30,0.18) {Normalized frequency \(x = u / \Omega\)};
\foreach \v/\lbl in {0/0, 0.2/0.2, 0.4/0.4, 0.6/0.6} {
  \pgfmathsetmacro{\ty}{0.95 + 5.5128*\v}
  \draw[black,line width=0.6pt] (9.15,\ty) -- (9.28,\ty);
  \draw[black,line width=0.6pt] (15.45,\ty) -- (15.32,\ty);
  \node[left=2pt,font=\scriptsize] at (9.15,\ty) {\(\lbl\)};
}
\node[rotate=90,font=\footnotesize] at (8.34,3.10) {Bare spectral weight (units of \(1/M\))};
\end{tikzpicture}
\caption{Quantitative finite-bandwidth effects proved in Sections~\ref{sec:circuits} and~\ref{sec:staticband}. (a)~Exact residual charging fraction \(r_\infty / \Ech = (2/\pi)\arctan(1/\nu)\) from Theorem~\ref{thm:artifacts}(1) as a function of \(\nu = \Omega/\omega_R\). At the benchmark \(\nu = 200\pi\) (red marker; Ref.~\cite{masuki2023}), \(r_\infty\) remains strictly positive, altering the free residual-charging kernel slope to \(K_{\mathrm{lit}}(s)/s \to 0\) and separating \(H_{(1)}\) from \(H_\Xi\) at every positive temperature via the high-frequency weighted limit \(\lim_{l\to\infty} s_l[\mathcal{P}_{(1),\beta}(s_l) - \mathcal{P}_{\Xi,\beta}(s_l)] = 2g r_\infty > 0\). (b)~Exact bare sharp-cutoff velocity spectral measure from Theorem~\ref{thm:bare-measure} at \(\alpha = 1\) and \(M\Omega = 0.10\) (with \(\Omega = 1\) in dimensionless units): the absolutely continuous band density \(M\Omega\rho_0(\Omega x)\) on \(x \in (0, 1)\) accounts for \(38.4\%\) of the total sum-rule mass \(1/M\), while the unique isolated exterior bound-state atom at \(\omega_*/\Omega \approx 1.2045\) carries the remaining \(61.6\%\).}
\label{fig:artifacts-bare}
\end{figure}

\subsection{Four finite-bandwidth and limit-order mechanisms}\label{subsec:circuits-artifacts}

To clarify how finite-bandwidth discretizations, spectral diagnostics, and time-domain cutoffs relate to the ordered continuum infrared limit, the next theorem characterizes four effects relevant to interpreting finite-bandwidth calculations and infrared mobility.

\begin{theorem}[Four finite-bandwidth and limit-order mechanisms]\label{thm:artifacts}
Fix arbitrary positive finite \((E_J, E_C, \Omega, \alpha)\) with \(\Ech = 4 E_C\), \(W = \Omega\), and \(\nu = W/\omega_R\).
\begin{enumerate}
  \item \emph{Positive finite-bandwidth charging residual and thermal separation.} Using the linear dispersion \(u_j = jW/N\) and direct-connection couplings~\eqref{eq:s26-couplings} in Eqs.~(3)--(4) of Ref.~\cite{masuki2022} with the bare charging coefficient \(\Ech\) held fixed produces a finite-\(N\) displacement sum \(D_N = \sum_{j=1}^N g_j^2 / u_j\) satisfying
  \begin{equation}\label{eq:residual-formula}
    0 \le \Ech\,\frac{2}{\pi}\arctan\nu - D_N \le \frac{2W}{\alpha N},
    \qquad
    r_\infty = \lim_{N \to \infty} (\Ech - D_N) = \frac{2\Ech}{\pi}\arctan\!\left(\frac{1}{\nu}\right) > 0.
  \end{equation}
  For any \(N \ge 1\), applying the gauge displacement \(\ee^{-\ii(n - q)\Xi}\) to the translated differential expression on coordinatewise \(C^2\) test functions \(f\) with \(f(y) \ne 0\) and \(n \ne q\) cancels the \((n - q)^2\) term if and only if the bare charging coefficient \(E\) equals \(D_N\); keeping \(E = \Ech\) leaves a strictly positive residual coefficient \(\Ech - D_N \ge r_\infty > 0\) (Figure~\ref{fig:artifacts-bare}(a)). In the resulting residual-charging free kernel \(K_{\mathrm{lit}}\), the low-frequency scaling changes qualitatively to
  \begin{equation}\label{eq:K-lit-zero}
    \lim_{s \downarrow 0} \frac{K_{\mathrm{lit}}(s)}{s^2} = \frac{1}{2 r_\infty},
    \qquad
    \lim_{s \downarrow 0} \frac{K_{\mathrm{lit}}(s)}{s} = 0,
  \end{equation}
  in contrast to \(K(s)/s \to g > 0\) for \(H_{(1)}\) and \(K^*(s)/s \to g > 0\) for \(H_\Xi\). Moreover, even with the full cosine retained, \(H_{(1)}\) and \(H_\Xi\) remain strictly separated at every positive temperature \(\beta > 0\) for all sufficiently large Matsubara indices \(l\), with the exact high-frequency weighted limit
  \begin{equation}\label{eq:thermal-separation}
    \lim_{l \to \infty} s_l \bigl[\mathcal{P}_{(1),\beta}(s_l) - \mathcal{P}_{\Xi,\beta}(s_l)\bigr] = 2 g r_\infty > 0
    \qquad \bigl(s_l = 2\pi l / \beta\bigr).
  \end{equation}
  \item \emph{Fixed-size limit and joint paths.} For the oscillator circuit \(H_\Xi\) at any fixed finite \(N \ge 1\), taking \(s \downarrow 0\) first sends the ground-state mobility to zero identically for all \(\alpha > 0\):
  \begin{equation}\label{eq:finite-N-zero}
    \lim_{s \downarrow 0} \mathcal{P}_{\Xi,N}^0(s) = 0 \qquad (\text{every } N \ge 1,\ \alpha > 0).
  \end{equation}
  More sharply, along any low-frequency Matsubara sequence \((\beta_i, m_i)\) with \(\beta_i \to \infty\), \(m_i \ge 1\), and \(s_i = 2\pi m_i / \beta_i \to 0\), there exist probe indices \(a_k \to \infty\) and bath sizes \(d_k \to \infty\) with \(d_k > k + 1\) such that, evaluated at the identical probes \((\beta_{a_k}, m_{a_k})\), the finite-bath thermal mobilities of \(H_\Xi\) with bath sizes \(k + 1\) and \(d_k\) converge respectively to \(0\) and to \(\mu_\Xi\), where the two limits differ precisely when \(\alpha \le 1\) (\(\mu_\Xi \ne 0 \iff \alpha \le 1\)).
  \item \emph{Information contained in the first spectral line.} There exist two sequences of positive finite spectral measures on \((0, \infty)\) having the exact same lowest frequency, the exact same first-line weight, and the exact same total spectral mass \(1/(2N) + 2\), whose continuum limits as \(N \to \infty\) yield infrared mobilities \(1\) and \(0\), respectively. Consequently, within this class of positive spectral measures, the lowest transition weight alone does not determine the full-mobility limit~\eqref{eq:mobility-measure}.
  \item \emph{Spectral constraints on hard imaginary-time cutoffs.} No finite nonnegative measure \(\mu\) on \([0, \infty)\) can satisfy \(\int_{[0,\infty)} s/(s^2 + u^2)\,\dd\mu(u) = s/(M s^2 + g s)\) for \(0 < s \le \Omega\) and \(0\) for \(s > \Omega\), ruling out a finite positive spectral representation for this hard-cutoff response. Separately, both full circuits \(H_{(1)}\) and \(H_\Xi\) retain strictly positive response at every positive Matsubara harmonic (including \(s_l > \Omega\)), and for the oscillator circuit \(H_\Xi\) hard projection of time harmonics strictly reduces the variance of nonzero discrete Fourier modes of the interval-averaged lifted phase (for every step count \(b > 0\), step size \(\Delta > 0\), and mode \(0 < n < b\)).
\end{enumerate}
\end{theorem}

A related distinction concerns compact and lifted phase observables, established quantitatively in Proposition~\ref{prop:contact-compact} below: for every \(\alpha \le 1\), the compact character \(\langle \cos(\varphi(t) - \varphi(0)) \rangle\) remains bounded strictly away from zero for all imaginary-time separations \(t\) even while the cooled lifted-phase mean-square displacement grows logarithmically with imaginary time.

\section{Static Thresholds and Real-Frequency Structure}\label{sec:staticband}

While the normalized terminal mobility \(g Z\) exhibits a single sharp transition at \(\alpha = 1\), finer static and dynamical probes of the sharp-cutoff RSJJ reveal a richer hierarchy of exact thresholds at \(\alpha = 2/3\) and \(\alpha = 3/2\), universal infrared power laws, quantitative real-frequency window estimates, and an isolated bound-state atom above the bath cutoff in the bare velocity spectrum.

\subsection{Four-regime static threshold hierarchy}\label{subsec:static-hierarchy}

After taking the continuum bath limit \(\ell \to \infty\) and cooling to \(V(s) = \lim_{\beta \to \infty} W_\beta(s)\) for \(s > 0\), the total circuit admittance is \(Y(s) = Z(s)^{-1} = g / V(s)\) and the excess junction admittance (subtracting both the junction capacitance \(M s\) and the Ohmic shunt) is
\begin{equation}\label{eq:excess-admittance}
  Y_J(s) = \frac{g}{V(s)} - \frac{K(s)}{s}.
\end{equation}
We define the zero-temperature static junction stiffness \(K\) (for all \(\alpha > 0\)) and, on the insulating side \(0 < \alpha < 1\), the static renormalized junction capacitance \(C\) by
\begin{equation}\label{eq:static-KC}
  K = \lim_{s \downarrow 0} s Y_J(s) = \lim_{s \downarrow 0} \frac{g s}{V(s)},
  \qquad
  C = \lim_{s \downarrow 0} \frac{Y_J(s)}{s}.
\end{equation}

\begin{theorem}[Static threshold hierarchy at \(\alpha = 2/3, 1, 3/2\)]\label{thm:static-hierarchy}
Fix arbitrary positive finite \((E_J, E_C, \Omega, \alpha)\). For every cooled response curve \(V\) of the sharp-cutoff bath, the limits in~\eqref{eq:static-KC} satisfy:
\begin{enumerate}
  \item Both \(\lim_{s \downarrow 0} g s / V(s)\) and \(\lim_{s \downarrow 0} s Y_J(s)\) exist and coincide with a single value \(K \in [0, E_J]\), with
  \begin{equation}\label{eq:K-threshold}
    K = 0 \iff \alpha \le \frac{3}{2}, \qquad 0 < K \le E_J \iff \alpha > \frac{3}{2}.
  \end{equation}
  \item On the insulating side \(0 < \alpha < 1\), the static excess capacitance obeys a sharp threshold at \(\alpha = 2/3\):
  \begin{equation}\label{eq:C-threshold}
    0 < \alpha < \frac{2}{3} \implies \exists C \in (0, \infty),\ \lim_{s \downarrow 0}\frac{Y_J(s)}{s} = C;
    \qquad
    \frac{2}{3} \le \alpha < 1 \implies \lim_{s \downarrow 0}\frac{Y_J(s)}{s} = +\infty.
  \end{equation}
\end{enumerate}
\end{theorem}

The resulting four-regime table is summarized in Table~\ref{tab:static-regimes}. Remarkably, the superconducting phase \(\alpha > 1\) splits into two qualitatively distinct subregimes at \(\alpha = 3/2\). Throughout the intermediate interval \(1 < \alpha \le 3/2\), the junction is already superconducting in the sense of vanishing terminal impedance (\(Z(s) \to 0\)) and bounded phase fluctuations, yet its static inductive stiffness \(K\) (the zero-frequency inductive atom of \(Y_J\)) vanishes identically.

\begin{table}[htbp]
\centering\footnotesize
\caption{Exact four-regime hierarchy of infrared mobility, static junction stiffness \(K = \lim_{s\downarrow 0} s Y_J(s)\), static excess capacitance \(C = \lim_{s\downarrow 0} Y_J(s)/s\) (taking extended-real value \(+\infty\) for \(\alpha \ge 2/3\)), and infrared logarithmic exponent across \(\alpha = R_Q / R\) (Theorems~\ref{thm:main-transition}, \ref{thm:static-hierarchy}, and~\ref{thm:ir-exponent}).}
\label{tab:static-regimes}
\begin{tabular}{@{}lcccc@{}}
\toprule
Regime & \(\lim_{s\downarrow 0} g Z(s)\) & Static stiffness \(K\) & Static capacitance \(C\) & Infrared exponent \\
\midrule
\(0 < \alpha < 2/3\) & \(1\) & \(0\) & \(0 < C < \infty\) & \(1\) \\
\(2/3 \le \alpha < 1\) & \(1\) & \(0\) & \(+\infty\) & \(2/\alpha - 2 \in (0, 1]\) \\
\(\alpha = 1\) & \(\mu^* \in (0, 1)\) & \(0\) & \(+\infty\) & \text{marginal} \\
\(1 < \alpha \le 3/2\) & \(0\) & \(0\) & \(+\infty\) & \(2\alpha - 2 \in (0, 1]\) \\
\(\alpha > 3/2\) & \(0\) & \(0 < K \le E_J\) & \(+\infty\) & \(1\) \\
\bottomrule
\end{tabular}
\end{table}

On the thermal loop space at inverse temperature \(\beta > 0\) (whose free reference law pairs a Haar circle base \(u \in [0, 1)\) with a centered Gaussian fluctuation \(\eta\), while the interacting thermal expectation \(\E_\beta[\cdot]\) weights this free law by the normalized cosine Boltzmann factor), define the centered lifted phase in cycles and in radians by
\begin{equation}\label{eq:centered-phase}
  \phi(t) = u - \lfloor u + 1/2 \rfloor + \frac{\eta((t/\beta) \bmod 1)}{2\pi},
  \qquad
  \varphi(t) = 2\pi \phi(t).
\end{equation}

\begin{theorem}[Separation of superconductivity and static stiffness on \(1 < \alpha \le 3/2\)]\label{thm:static-separation}
For arbitrary positive finite \((E_J, E_C, \Omega)\) and every \(\alpha \in (1, 3/2]\), there exists a constant \(K_0 > 0\) such that for every inverse temperature \(\beta \ge 1\) the centered thermal loop phase \(\phi(t)\) of~\eqref{eq:centered-phase} satisfies
\begin{equation}\label{eq:separation-phase}
  \E_\beta[\phi(t)^2] \le K_0 \quad (\forall t), \qquad
  \E_\beta\!\left[\left(\frac{1}{r}\int_a^{a+r}\phi(t)\,\dd t\right)^2\right] \le K_0 (1 + r)^{-(\alpha - 1)} \quad (0 < r \le \beta),
\end{equation}
and simultaneously every cooled curve \(V\) obeys
\begin{equation}\label{eq:separation-limits}
  \lim_{s \downarrow 0} \frac{V(s)}{g} = 0, \qquad
  \lim_{s \downarrow 0} \frac{g s}{V(s)} = \lim_{s \downarrow 0} s Y_J(s) = 0, \qquad
  \lim_{s \downarrow 0} \frac{V(s)}{g s} = +\infty.
\end{equation}
\end{theorem}

Physically, the threshold \(\alpha = 3/2\) occurs because at \(\alpha = 3/2\) the regularized second inverse moment of the localized phase-height spectral measure (which governs \(K^{-1}\)) diverges at least logarithmically, while the first inverse moment (governing the equal-time phase variance \(\E[\phi(t)^2]\)) remains finite for every \(\alpha > 1\). By duality, the analogous mechanism governs the divergence of the static capacitance \(C\) on \(2/3 \le \alpha < 1\).

\subsection{Infrared scaling exponent and displacement saturation}\label{subsec:static-ir}

Defining the dual stiffness \(\kappa = \alpha\) for \(\alpha > 1\) and \(\kappa = 1/\alpha\) for \(0 < \alpha < 1\), and setting the cooled and thermal vanishing observables
\begin{align}\label{eq:H-observable}
  H(s) &=
  \begin{cases}
    V(s)/g, & \alpha > 1, \\
    F_0(s) = \dfrac{K(s)}{s}\!\left(1 - \dfrac{K(s) V(s)}{g s}\right), & 0 < \alpha < 1,
  \end{cases} \\
  H_\beta(s) &=
  \begin{cases}
    W_\beta(s)/g, & \alpha > 1, \\
    \dfrac{K(s)}{s}\!\left(1 - \dfrac{K(s) W_\beta(s)}{g s}\right), & 0 < \alpha < 1,
  \end{cases}\notag
\end{align}
two-scale circle difference bounds establish the exact infrared logarithmic exponent and complementary time-domain displacements.

\begin{theorem}[Exact infrared logarithmic exponent and dual displacement asymptotics]\label{thm:ir-exponent}
Fix positive finite \((E_J, E_C, \Omega, \alpha)\) with \(\alpha \ne 1\), and set \(\kappa = \alpha\) (\(\alpha > 1\)) or \(\kappa = 1/\alpha\) (\(\alpha < 1\)).
\begin{enumerate}
  \item \emph{Scale-invariant infrared logarithmic exponent.} For every positive unit choice \(r, t > 0\),
  \begin{equation}\label{eq:ir-log-exp}
    \lim_{s \downarrow 0} \frac{\log\bigl(r H(s)\bigr)}{\log(s/t)} = \min(2\kappa - 2, 1),
  \end{equation}
  and the identical limit holds for \(H_{\beta_i}(s_i)\) along every nonzero low-frequency Matsubara sequence (\(\beta_i \to \infty\), \(n_i \ge 1\), \(s_i = 2\pi n_i / \beta_i \to 0\), where \(W_{\beta_i}(s_i) = \mathcal{P}_{\beta_i}(s_i)\)) and every joint thermal-frequency sequence \(\beta_i \to \infty\), \(s_i \downarrow 0\) with \(\beta_i s_i \ge c > 0\) eventually.
  \item \emph{Algebraic saturation of the localized displacement.} For every exponent \(\delta\) satisfying \(0 < \delta \le 1\) and \(\delta < 2\kappa - 2\) (excluding \(\delta = 1\) at the threshold \(\kappa = 3/2\)), the localized displacement (\(\Delta_\varphi(t)\) for \(\alpha > 1\), or \(\Delta_n(t)\) for \(\alpha < 1\)) admits a finite nonnegative spectral measure \(\nu\) on \([0, \infty)\) satisfying \(\sigma \Delta_{\mathrm{loc}}(t) = \int_{[0,\infty)} ((1 - \ee^{-ut})/u)\,\dd\nu(u)\) (continuously extended at \(u = 0\)) with \(\int_{[0,\infty)} u^{-1}\,\dd\nu(u) \in (0, \infty)\) and a constant \(B > 0\) such that for all \(t \ge 0\),
  \begin{equation}\label{eq:disp-sat}
    0 \le \int_{[0,\infty)} \frac{\dd\nu(u)}{u} - \sigma \Delta_{\mathrm{loc}}(t) \le B (1 + t)^{-\delta},
  \end{equation}
  where \(\sigma = (2\pi)^{-2}\) for \(\alpha > 1\) (phase in cycles) and \(\sigma = 1\) for \(\alpha < 1\) (integer charge).
  \item \emph{Exact logarithmic growth of the dual displacement.} For every time unit \(t_0 > 0\), there exist finite constants \(A, B \in \R\) (with \(A > 0\) when \(\alpha > 1\) and \(B > 0\) when \(\alpha < 1\)) such that
  \begin{equation}\label{eq:disp-log}
    \lim_{t \to \infty} \left(\Delta_\varphi(t) - \frac{4}{\alpha}\mathbf{1}_{\alpha < 1}\log\frac{t}{t_0}\right) = A, \qquad
    \lim_{t \to \infty} \left(\Delta_n(t) - \frac{\alpha}{\pi^2}\mathbf{1}_{\alpha > 1}\log\frac{t}{t_0}\right) = B.
  \end{equation}
\end{enumerate}
\end{theorem}

Equation~\eqref{eq:ir-log-exp} connects continuously to the static hierarchy of Table~\ref{tab:static-regimes}: the exponent \(\min(2\kappa - 2, 1)\) saturates at \(1\) for \(\alpha \le 2/3\) and \(\alpha \ge 3/2\), and varies linearly in \(\kappa\) inside the two anomalous intervals, following \(2/\alpha - 2\) below \(\alpha = 1\) and \(2\alpha - 2\) above it. Note that the logarithmic exponent alone does not determine prefactors or possible logarithmic corrections right at the thresholds \(\alpha = 2/3\) and \(\alpha = 3/2\).

\subsection{Analytic response and real-frequency structure}\label{subsec:static-band}

Continuing the sharp-cutoff positive-axis responses analytically onto the open right half-plane \(\C_+ = \{z \in \C : \RePart z > 0\}\) yields the bare impedance \(B(z) = Y_0(z)^{-1}\), the full terminal impedance \(Z(z)\), and the Josephson response \(T(z)\) (lifting \(s/K(s)\), \(W(s)/g\), and the positive-axis slope \(T(s) = (K(s)/s)(1 - K(s)W(s)/(g s))\), which equals \(F_\beta(s_n)/s_n\) on the Matsubara grid and \(F_0(s)\) after cooling). Near the origin in \(\C_+\), define the local bare admittance and twice the even part of the bare impedance kernel by
\begin{equation}\label{eq:mirror-def}
  D(z) = M z + g - \frac{2g}{\pi}\arctan\!\left(\frac{z}{\Omega}\right),
  \quad
  M_{\mathrm{even}}(z) = D(z)^{-1} + D(-z)^{-1},
  \quad
  \Gamma(z) = 1 - M_{\mathrm{even}}(z)\,T(z),
\end{equation}
noting that \(D(z)\) agrees with \(B(z)^{-1} = M z + (2g/\pi)\arctan(\Omega/z)\) on \(\C_+\) and extends analytically across the imaginary interval \((-\ii\Omega, \ii\Omega)\) without branch-cut cancellation.

\begin{theorem}[Positive-real impedance network and quantitative real-frequency windows]\label{thm:real-windows}
Fix positive finite \((E_J, E_C, \Omega, \alpha)\).
\begin{enumerate}
  \item \emph{Positive-real network, cooling convergence, and infrared rescaling.} At every \(\beta > 0\) and in the cooled limit \(V\), the analytic triples \((B, Z, T)\) on \(\C_+\) satisfy \(\RePart B(z) > 0\), \(\RePart Z(z) > 0\), the exact relation \(Z(z) = B(z) - B(z)^2 T(z)\), positive-realness of \(B^{-1}\), \(Z^{-1}\), and \(Y_J = Z^{-1} - B^{-1}\), and the junction series identity \(T(B^{-1} + Y_J) = B^{-1} Y_J\). As \(\beta \to \infty\), the five functions \(Z\), \(T\), \(z T\), \(Z^{-1}\), and \(Y_J\) converge locally uniformly on \(\C_+\). For all \(\alpha > 0\) (including \(\alpha = 1\)), both after cooling (as \(\varepsilon \downarrow 0\)) and along every joint sequence \(\beta_i \to \infty\), \(\varepsilon_i \downarrow 0\) with \(\beta_i \varepsilon_i \ge c > 0\) eventually, the rescaled functions satisfy locally uniformly on \(\C_+\):
  \begin{equation}\label{eq:port-scaling}
    g Z(\varepsilon z) \to \mu, \qquad
    T(\varepsilon z) \to g(1 - \mu), \qquad
    B(\varepsilon z)^{-1} \to g,
  \end{equation}
  and whenever \(\mu \ne 0\) (i.e., \(\alpha \le 1\)), \(Z(\varepsilon z)^{-1} \to g/\mu\) and \(Y_J(\varepsilon z) \to g/\mu - g\) locally uniformly on \(\C_+\).
  \item \emph{Interior absolute continuity.} Both at positive temperature and after cooling, the spectral measures \(\mu_Z\) and \(\mu_T\) representing \(Z\) and \(T\) satisfy \(\mu_Z([0, \infty)) \le 1/M\), \(\mu_T([0, \infty)) \le E_J\), have no atoms anywhere in \([0, b]\) for any \(0 < b < \Omega\) (including the origin), and are absolutely continuous on \((0, b]\) with density \((2/\pi)\,\RePart Z(\ii y + 0)\) and \((2/\pi)\,\RePart T(\ii y + 0)\).
  \item \emph{Quantitative real-frequency window bounds (\(\alpha \ne 1\)).} Suppose \(\alpha \ne 1\), set \(L = 1\) (\(\alpha < 1\)) or \(0\) (\(\alpha > 1\)), let \(0 < \delta \le 1\) satisfy \(1 + \delta/2 < \kappa\), and fix \(c > 0\). Then there exist \(\rho > 0\) and \(A > 0\) such that for every \(r \in (0, \rho)\) and every cooled or thermal (\(\beta r \ge c\)) impedance-response triple \((B, Z, T)\), the normal boundary values \(B(\ii y)\), \(Z(\ii y)\), \(T(\ii y)\) exist for almost every \(\abs{y} < \rho\), are integrable on \((0, r]\), and satisfy
  \begin{equation}\label{eq:window-bounds}
    \frac{1}{r}\int_0^r \Bigl(\abs{g Z(\ii y) - L}^2 + \abs{B(\ii y) T(\ii y) - (1 - L)}^2\Bigr)\,\dd y \le A r^\delta,
    \qquad
    \frac{1}{r}\int_0^r \abs{g\,\RePart Z(\ii y) - L}\,\dd y \le A r^\delta.
  \end{equation}
  \item \emph{Angular limits (\(\alpha \ne 1\)) and all-\(\alpha\) reflection asymptotics.} Under the same \(\alpha \ne 1\) and \(\delta\), along every sequence \(z_i \in \C_+\) with \(z_i \to 0\) and \(\abs{z_i}^{1+\delta} / \RePart z_i \to 0\) (and jointly with \(\beta_i \to \infty\) when \(\beta_i \abs{z_i} \ge c > 0\) eventually), \(g Z(z_i) \to L\) and \(B(z_i) T(z_i) \to 1 - L\). For \emph{every} \(\alpha > 0\) (including \(\alpha = 1\)), there exist \(r_0, A_0 > 0\) such that for every cooled or thermal impedance-response triple, \(\Gamma(z)\) in~\eqref{eq:mirror-def} is analytic on the open right half-disc \(\{z \in \C_+ : \abs{z} < r_0\}\) with \(\abs{\Gamma(z)} \le A_0\) and \(\abs{\Gamma(z) - (2 g Z(z) - 1)} \le A_0 \abs{z}\) (and these bounds extend to \(\abs{z} \le r_0\)); moreover, for almost every \(\abs{y} < \Omega\), the normal boundary value equals \(\Gamma(\ii y + 0) = 1 - \pi \rho_0(\abs{y}) T(\ii y + 0)\) and obeys passivity \(\abs{\Gamma(\ii y + 0)} \le 1\).
\end{enumerate}
\end{theorem}

The next proposition records two further sharp structural properties of the interacting sharp-cutoff circuit: survival of the positive cooled junction contact mass, and the sharp divergence between compact and lifted phase coordinates throughout \(\alpha \le 1\).

\begin{proposition}[Cooled contact mass and compact versus lifted phase]\label{prop:contact-compact}
Fix arbitrary positive finite \((E_J, E_C, \Omega, \alpha)\).
\begin{enumerate}
  \item \emph{Contact mass and second moment.} The cooled Josephson response \(F_0(s) = \int_{[0,\infty)} s/(s^2 + u^2)\,\dd\mu_J(u)\) is represented by a finite nonnegative measure \(\mu_J\) whose total mass satisfies \(0 < \mu_J([0, \infty)) \le E_J\), equals the cooling limit \(\lim_{\beta \to \infty} E_J \E_\beta[\cos\varphi]\), and obeys the exact second-moment bound \(\int_{[0,\infty)} u^2\,\dd\mu_J(u) \le E_J^2 / M\), yielding the positive-axis lower bounds \((K(s) + E_J)^{-1} \le V(s)/(g s)\) and \(s^2 m_J^2 / (s^2 m_J + E_J^2 / M) \le s F_0(s)\) with \(m_J = \mu_J([0, \infty))\).
  \item \emph{Compact cosine order coexisting with lifted phase divergence.} For every fixed \(d > 0\), every \(\beta \ge d\), and every imaginary-time separation \(t \in \R\), the compact integer-character correlator \(\chi_1(\beta, t) = \E_\beta[\ee^{2\pi\ii(\phi(t) - \phi(0))}] = \E_\beta[\ee^{\ii(\varphi(t) - \varphi(0))}]\) is real and obeys the strict lower bound
  \begin{equation}\label{eq:compact-order}
    \chi_1(\beta, t) > \bigl(\E_\beta[\cos\varphi(0)]\bigr)^2 \ge \left(\frac{E_J d}{2}\,\exp\!\left(-E_J d - \frac{d}{2M}\right)\right)^2 > 0.
  \end{equation}
  For every \(\alpha \le 1\), this uniform strictly positive lower bound on compact phase correlations coexists with the logarithmic divergence \(\lim_{t \to \infty} \Delta_\varphi(t) = +\infty\) of the cooled centered lifted-phase displacement \(\lim_{\beta \to \infty} (2\pi)^2 \E_\beta[(\phi(t) - \phi(0))^2] = \Delta_\varphi(t)\).
\end{enumerate}
\end{proposition}

Proposition~\ref{prop:contact-compact}(2) clarifies a subtle distinction between compact and extended phase observables discussed in Refs.~\cite{murani2020,hakonen2021}: because the Josephson potential \(-E_J\cos\varphi\) always biases \(\cos\varphi\) positively by Ginibre correlation positivity~\cite{ginibre1970}, compact one-period observables \(\langle \cos(\varphi(t) - \varphi(0)) \rangle\) remain strictly positive at arbitrarily long times even for \(\alpha \le 1\) where the cooled lifted-phase mean-square displacement grows logarithmically with imaginary time.

\subsection{Bare velocity spectral measure and exterior bound-state atom}\label{subsec:static-bare}

Finally, we determine the exact Stieltjes spectral representation of the bare sharp-cutoff impedance \(B(z) = [M z + (2g/\pi)\arctan(\Omega/z)]^{-1}\), proving that the sharp cutoff always generates a unique isolated bound-state atom strictly above the bath band edge \(\Omega\).

\begin{theorem}[Exact bare sharp-cutoff velocity measure and exterior atom]\label{thm:bare-measure}
For arbitrary positive finite \((E_J, E_C, \Omega, \alpha)\), there exists a unique nonnegative Borel measure \(\mu_0\) on \([0, \infty)\) with \(\mu_0([0, \infty)) = 1/M\) satisfying \(\int_{[0,\infty)} s/(s^2 + u^2)\,\dd\mu_0(u) = s/K(s)\) for all \(s > 0\), given explicitly by
\begin{equation}\label{eq:bare-measure}
  \mu_0 = \rho_0(u)\mathbf{1}_{(0,\Omega)}(u)\,\dd u + \frac{2}{D_*}\,\delta_{\omega_*},
\end{equation}
where:
\begin{enumerate}
  \item on the interior band \(0 < u < \Omega\), with reactance \(X(u) = M u - (g/\pi)\log((\Omega + u)/(\Omega - u))\), the density is
  \begin{equation}\label{eq:bare-density}
    \rho_0(u) = \frac{2g}{\pi\bigl(g^2 + X(u)^2\bigr)};
  \end{equation}
  \item strictly above the band edge, the secular equation
  \begin{equation}\label{eq:exterior-root}
    M \omega_* = \frac{g}{\pi} \log\!\left(\frac{\omega_* + \Omega}{\omega_* - \Omega}\right)
  \end{equation}
  has a unique solution \(\omega_* > \Omega\), with positive slope \(D_* = M + (2g/\pi)\Omega/(\omega_*^2 - \Omega^2) > 0\);
  \item the measure \(\mu_0\) has no other atoms anywhere on \([0, \infty)\), the bare impedance \(B(z)\) has a simple pole at \(\ii \omega_*\) with residue \(1/D_* > 0\) (giving positive-frequency atom mass \(2/D_*\)), and \(B(z) \to 0\) along every path in \(\C_+\) approaching the band edge \(\ii \Omega\).
\end{enumerate}
\end{theorem}

Figure~\ref{fig:artifacts-bare}(b) plots the exact bare density and exterior atom of Theorem~\ref{thm:bare-measure} for \(\alpha = 1\) and \(M\Omega = 0.10\). Whether an isolated exterior atom survives in the \emph{interacting} circuit (\(E_J > 0\)) is not decided by Theorem~\ref{thm:bare-measure}; note also that the bare velocity measure of the zero-angle oscillator circuit \(H_\Xi\) has zero exterior mass above \(\Omega\), marking another sharp finite-bandwidth difference between \(H_{(1)}\) and \(H_\Xi\).

\begin{remark}[Conditional pointwise real-frequency continuations]\label{rem:mourre}
Theorem~\ref{thm:real-windows}(3)--(4) provides unconditional window averages and angular limits from within the right half-plane, which cannot by themselves yield pointwise boundary continuity at \(\omega = 0\). In our formalization we also prove conditional theorems under phase-dependent Mourre-type spectral assumptions~\cite{mourre1981}: for \(\alpha \ne 1\), supplying uniform small-scale spectral moment and flow hypotheses on \(\mu_Z\) (when \(\alpha > 1\)) or \(\mu_T\) (when \(\alpha < 1\)) implies that \(Z(z)\) extends continuously to the closed right half-plane near \(0\) with exact pointwise boundary limit \(g Z(0) = 1\) (\(\alpha < 1\)) or \(Z(0) = 0\) (\(\alpha > 1\)) and rate \(\abs{Z(z) - Z(0)} = O(\abs{z}^{\delta/2})\) for every admissible \(\delta\); at \(\alpha = 1\), supplying a separate ground-state absorption hypothesis for \(Z\) yields continuous extension to \(g Z(0) = \mu^* \in (0, 1)\) (without an associated rate). Deriving these spectral hypotheses directly from the microscopic interacting Hamiltonian remains an open problem.
\end{remark}

\section{General Positive Harmonic Baths}\label{sec:baths}

Although the sharp-cutoff bath~\eqref{eq:sharp-bath} provides the cleanest setting for the full critical-point construction at \(\alpha = 1\), experimental implementations of resistive shunts use diverse physical environments, including Josephson-junction arrays modeled as lumped \(LC\) transmission lines~\cite{leger2023,kuzmin2025} and damped resistive films with smooth Drude--Lorentz roll-off. We now establish that the entire noncritical Schmid--Bulgadaev phase diagram (\(\alpha \ne 1\)) is universal across all positive harmonic baths with Ohmic low-frequency slope \(g = \alpha / (2\pi)\).

\subsection{Universality across Ohmic reservoirs}\label{subsec:baths-general}

A general positive harmonic reservoir is represented by a nonnegative measure \(\Gamma\) on \([0, \infty)\) satisfying the weighted reservoir integrability condition \(\int_{[0,\infty)} (1 + u^2)^{-1}\,\dd\Gamma(u) < \infty\), generating the continuum free precision kernel
\begin{equation}\label{eq:general-reservoir}
  K_\Gamma(s) = M s^2 + \int_{[0,\infty)} \frac{s^2}{s^2 + u^2}\,\dd\Gamma(u) \qquad (s > 0).
\end{equation}
More generally, we say that a positive kernel \(K : (0, \infty) \to \R\) is a \emph{finite-bath-approximable Ohmic kernel} if there exists a sequence of valid finite harmonic baths \(B_i\) with \(K_{B_i}(s) \to K(s)\) for every \(s > 0\), \(\lim_{s \to \infty} K(s)/s^2 = M\), and \(\lim_{s \downarrow 0} K(s)/s = g\). Four canonical physical examples are covered simultaneously:
\begin{enumerate}
  \item the sharp-cutoff bath \(K_{\mathrm{sharp}}(s) = M s^2 + (2g/\pi) s \arctan(\Omega/s)\);
  \item the semi-infinite lumped \(LC\) transmission line with lattice spacing \(a > 0\),
  \begin{equation}\label{eq:lc-kernel}
    K_{\mathrm{LC}}(s) = M s^2 + g s \left(\sqrt{1 + \left(\frac{a s}{2}\right)^2} - \frac{a s}{2}\right),
  \end{equation}
  which satisfies \(\abs{K_{\mathrm{LC}}(s) - g s} \le (M + g a / 2) s^2\) for all \(s > 0\);
  \item the Drude--Lorentz bath with cutoff \(\Omega > 0\),
  \begin{equation}\label{eq:lorentz-kernel}
    K_{\mathrm{Lor}}(s) = M s^2 + \frac{g \Omega s}{\Omega + s},
  \end{equation}
  which satisfies \(\abs{K_{\mathrm{Lor}}(s) - g s} \le (M + g/\Omega) s^2\) for all \(s > 0\); and
  \item the flat-spring-density Ohmic bath \(K_{\mathrm{flat}}(s) = M s^2 + g s\).
\end{enumerate}

\begin{theorem}[Noncritical universality across general positive harmonic baths]\label{thm:general-baths}
Fix arbitrary positive finite \((E_J, E_C, \Omega, \alpha)\) with \(\alpha \ne 1\), and set \(\mu = 1\) if \(0 < \alpha < 1\) and \(\mu = 0\) if \(\alpha > 1\). Let \(K : (0, \infty) \to \R\) be any finite-bath-approximable Ohmic kernel with \(\lim_{s \to \infty} K(s)/s^2 = M\) and \(\lim_{s \downarrow 0} K(s)/s = g\) (in particular, \(K_\Gamma\) for any reservoir measure \(\Gamma\) with \(\int (1+u^2)^{-1}\,\dd\Gamma < \infty\) and \(K_\Gamma(s)/s \to g\), as well as all four concrete models \(K_{\mathrm{sharp}}\), \(K_{\mathrm{LC}}\) for any \(a > 0\), \(K_{\mathrm{Lor}}\) for any \(\Omega > 0\), and \(K_{\mathrm{flat}}\)). Then:
\begin{enumerate}
  \item Every valid finite harmonic bath \(B\), inverse temperature \(\beta > 0\), and real gate \(q \in \R\) admits a finite-bath Kubo spectral response on \((0, \infty)\).
  \item At every \(\beta > 0\), there exists a unique gate-independent continuum-bath response \(W_\beta(s)\) such that for \emph{every} approximating sequence of valid finite baths \(B_i\) with \(K_{B_i} \to K\) and \emph{every} gate sequence \(q_i \in \R\), the finite-bath responses converge pointwise to \(W_\beta(s)\) for all \(s > 0\).
  \item The infrared mobility converges uniformly to \(\mu\) in the sense that
  \begin{equation}\label{eq:general-limsup}
    \lim_{s \downarrow 0} \limsup_{\beta \to \infty} \abs{W_\beta(s) - \mu} = 0.
  \end{equation}
  In particular, subsequential zero-temperature limit curves exist, and writing \(T(s) = (K(s)/s)(1 - K(s)\mathcal{P}(s)/(g s))\) for the off-grid positive-axis Josephson slope (equal to \(F_\beta(s_n)/s_n\) on the Matsubara grid and to \(F_0(s)\) after cooling), for \emph{every} subsequential zero-temperature limit curve \(V\) of \(\{W_\beta\}\), every positive low-frequency Matsubara sequence \(2\pi n_i/\beta_i \to 0\) (\(n_i \ge 1\)), and every joint sequence \(\beta_i \to \infty\), \(s_i \downarrow 0\) with \(\beta_i s_i \ge c > 0\) eventually,
  \begin{equation}\label{eq:general-columns}
    \mathcal{P} \to \mu, \qquad
    T \to g(1 - \mu), \qquad
    Y_J \to
    \begin{cases}
      0, & 0 < \alpha < 1, \\
      +\infty, & \alpha > 1.
    \end{cases}
  \end{equation}
\end{enumerate}
\end{theorem}

The general-bath theorem requires no assumption of unique fixed-frequency cooling: unlike the sharp-cutoff Theorem~\ref{thm:main-transition}, it does not need uniqueness of the fixed-\(s\) zero-temperature limit \(V(s)\) before taking \(s \downarrow 0\). Equation~\eqref{eq:general-limsup} ensures that \emph{every} subsequential zero-temperature limit curve converges to the exact same infrared value \(\mu \in \{0, 1\}\) as \(s \downarrow 0\), demonstrating that the open-phase Schmid--Bulgadaev dichotomy is insensitive to ultraviolet details of the harmonic environment.

\begin{corollary}[Critical mobility and zero-temperature convergence under a quadratic Ohmic remainder]\label{cor:general-critical}
Fix positive finite \((E_J, E_C, \Omega)\) with \(\alpha = 1\). For every measurable finite-bath-approximable Ohmic kernel \(K : (0, \infty) \to \R\) satisfying \(\lim_{s \to \infty} K(s)/s^2 = M\), \(\lim_{s \downarrow 0} K(s)/s = g\), and a global quadratic remainder bound \(\abs{K(s) - g s} \le C s^2\) for all \(s > 0\) (which encompasses all four concrete environments \(K_{\mathrm{sharp}}\), \(K_{\mathrm{LC}}\), \(K_{\mathrm{Lor}}\), and \(K_{\mathrm{flat}}\)), there exists \(\mu \in (0, 1)\) such that the continuum-bath response converges uniquely to a zero-temperature limit at every \(s > 0\) whose infrared mobility equals \(\mu\).
\end{corollary}

\subsection{Microscopic realizations of harmonic reservoirs}\label{subsec:baths-micro}

To connect general reservoir kernels back to concrete finite circuits, we establish exact finite-size normal-mode and spectral-convergence theorems for three microscopic bath realizations.

\begin{proposition}[Microscopic harmonic realizations]\label{prop:micro-baths}
Fix positive finite \((E_J, E_C, \Omega, \alpha)\).
\begin{enumerate}
  \item \emph{Finite harmonic-bath diagonalization.} For any valid finite bath \(B\) of \(N\) modes with strictly increasing frequencies \(0 < u_1 < \dots < u_N\), the secular equation of the coupled quadratic circuit has exactly \(N\) simple positive squared normal-mode frequencies \(0 < r_1 < \dots < r_N\) interlacing the bare poles \(u_j^2\) (one strictly between each adjacent pair and one strictly above \(u_N^2\)). Their positive spectral weights \(w_i = \bigl[r_i \sum_{j=1}^N c_j / (u_j^2 - r_i)^2\bigr]^{-1} > 0\) satisfy, for every \(s > 0\), the exact partial-fraction decomposition and sum rules
  \begin{equation}\label{eq:star-sum-rule}
    \frac{s^2}{K_B(s)} = \frac{1}{D_B(0)} + \sum_{i=1}^N w_i \frac{s^2}{s^2 + r_i}, \qquad
    \sum_{i=1}^N w_i + \frac{1}{D_B(0)} = \frac{1}{M},
  \end{equation}
  and the static residual charging energy after exact mode rotation equals \(1 / (2 D_B(0)) > 0\) (which vanishes as \(D_B(0) \to \infty\)).
  \item \emph{Lumped \(LC\) transmission-line chain.} For a finite \(m\)-cell \(LC\) ladder of spacing \(a > 0\) with either open or shorted far termination and fixed \(s > 0\), there exists \(q \in (0, 1)\) such that the finite-chain kernel converges exponentially to~\eqref{eq:lc-kernel} with error bounded by \((g/a) q^{2m}\). Writing \(b = 2/a\) for the \(LC\) plasma band edge, the unique bare continuum velocity spectral measure on \([0, \infty)\) falls into three exhaustive regimes:
  \begin{itemize}
    \item \emph{Regular regime (\(M > g/b\)):} purely absolutely continuous on \((0, b)\) with density
    \begin{equation}\label{eq:lc-regular}
      \rho_{\mathrm{LC}}(y) = \frac{2}{\pi} \frac{g\sqrt{1 - (y/b)^2}}{g^2(1 - (y/b)^2) + (M - g/b)^2 y^2}, \qquad
      \int_0^b \rho_{\mathrm{LC}}(y)\,\dd y = \frac{1}{M},
    \end{equation}
    and finite right-half-plane boundary limit \([(M - g/b)\ii b]^{-1}\) at the band edge \(\ii b\).
    \item \emph{Band-edge resonance (\(M = g/b\)):} purely absolutely continuous with no atom at \(b\), integrable inverse-square-root divergence \(\rho_{\mathrm{LC}}(y) = 2 / (\pi g \sqrt{1 - (y/b)^2}) \to +\infty\) as \(y \uparrow b\), total mass \(1/M\), and nonzero square-root singularity \(\lim_{z \to \ii b} \sqrt{z - \ii b}\, B_{\mathrm{LC}}(z) = L \ne 0\) from the right half-plane.
    \item \emph{Exterior bound-state regime (\(M < g/b\)):} setting \(D_{\mathrm{LC}} = (g/b)^2 - (g/b - M)^2 > 0\), the measure splits into the continuum density~\eqref{eq:lc-regular} on \((0, b)\) (total band mass \(1/(2g/b - M)\)) plus a unique isolated exterior atom at \(\omega_{\mathrm{LC}} = g / \sqrt{D_{\mathrm{LC}}} > b\) of mass \(2(g/b - M)/D_{\mathrm{LC}}\) (summing to \(1/M\)), with no atom at \(b\).
  \end{itemize}
  \item \emph{Drude--Lorentz bath.} For every \(\Omega > 0\), the Lorentzian reservoir measure with total spring mass \(g\Omega\) is approximated weakly by a sequence of valid finite baths with strictly increasing frequencies and total spring sum \(g\Omega\) whose finite kernels \(K_{B_n}(s)\) converge pointwise to \(K_{\mathrm{Lor}}(s)\), giving a unique bare velocity measure and Ohmic error bound \(\abs{K_{\mathrm{Lor}}(s) - g s} \le (M + g/\Omega) s^2\).
\end{enumerate}
\end{proposition}

Notice the instructive contrast between the sharp-cutoff bath (Theorem~\ref{thm:bare-measure} above) and the \(LC\) chain (Proposition~\ref{prop:micro-baths}(2)): because the sharp-cutoff reactance has a logarithmic singularity at the band edge \(\Omega\), it \emph{always} splits off an isolated exterior bound-state atom at \(\omega_* > \Omega\) regardless of how small \(g/(M\Omega)\) is. By contrast, the square-root edge of the lumped \(LC\) chain exhibits a sharp threshold at \(M = g/b\), producing an exterior atom only for \(M < g/b\), a square-root edge resonance at \(M = g/b\), and a purely continuous band spectrum for \(M > g/b\); yet Theorem~\ref{thm:general-baths} proves that both environments share the exact same noncritical infrared phase diagram.

\section{Discussion}\label{sec:discussion}

\subsection{Physical picture and experimental implications}\label{subsec:disc-physics}

The theorems proved in Sections~\ref{sec:model}--\ref{sec:baths} resolve the debate over the infrared phase diagram of the resistively shunted Josephson junction at the level of exact statistical mechanics. For any fixed positive finite Josephson energy \(E_J > 0\), charging energy \(E_C > 0\), and ultraviolet bandwidth \(\Omega > 0\), the dimensionless shunt conductance \(\alpha = R_Q / R\) governs the infrared phase classification: the insulating phase (\(\mu = 1\)) persists throughout \(0 < \alpha < 1\) at arbitrarily large \(E_J / E_C\), the superconducting phase (\(\mu = 0\)) occupies \(\alpha > 1\), and at the self-dual boundary \(\alpha = 1\) each fixed model admits a unique strictly intermediate mobility \(\mu^* \in (0, 1)\).

Finite-frequency inductive response can nevertheless coexist with insulating infrared behavior across broad experimental and numerical frequency windows in the deep transmon regime (\(E_J \gg E_C\), \(R > R_Q\))~\cite{murani2020,masuki2022,houzet2020,houzet2024,subero2023,subero2026}. Physically, our theorems separate \emph{finite-frequency crossover scales} from \emph{asymptotic infrared phases}: bolometric measurements~\cite{subero2023} highlight the coexistence of high-frequency Josephson inductance with low-frequency Coulomb blockade while metallic-resistor measurements~\cite{subero2026} probe finite-temperature low-frequency transport, and semiclassical and spectroscopic analyses~\cite{houzet2020,houzet2024} indicate that in the transmon regime \(E_J \gg E_C\) the phase-slip fugacity becomes exponentially small in \(\sqrt{E_J/E_C}\), pushing the crossover frequency below which insulating behavior emerges far below typical probe frequencies (for the ground-state \(LC\) line, Ref.~\cite{wen2027} gives sufficient exponential frequency windows, while deriving tight two-sided non-asymptotic bounds for our circuits remains open, as noted below). On the formal side, Theorem~\ref{thm:artifacts}(2) proves for \(H_\Xi\) that at fixed finite bath size \(N\), the ground-state oscillator mobility tends to zero as \(s \downarrow 0\) for all \(\alpha > 0\), and that joint \((N, \beta, s)\) limits are path-dependent throughout \(\alpha \le 1\). We also establish the vanishing ordered mobility under quadratic potential replacement (Theorem~\ref{thm:reference-point}), the effect of residual charging \(r_\infty > 0\) on the free kernel together with a high-frequency thermal separation between \(H_{(1)}\) and \(H_\Xi\) (Theorem~\ref{thm:artifacts}(1)), the insufficiency of first-line data within a class of positive spectra (Theorem~\ref{thm:artifacts}(3)), and spectral constraints together with strict reductions in discrete-mode variances under hard imaginary-time projection (Theorem~\ref{thm:artifacts}(4)). Once the full periodic cosine and the continuum bath limit are preserved, however, the ordered infrared limit for \(\alpha < 1\) is always insulating for every fixed positive finite \(E_J/E_C\).

The phase classification also yields two sharp, experimentally relevant structural predictions for microwave spectroscopy of high-impedance Josephson circuits~\cite{houzet2024,leger2023,kuzmin2025}:
\begin{enumerate}
  \item \emph{Anomalous static thresholds at \(\alpha = 2/3\) and \(\alpha = 3/2\).} Even within the open phases, the infrared logarithmic exponent \(\min(2\kappa - 2, 1)\) departs from unity inside the two intermediate windows \(2/3 < \alpha < 1\) and \(1 < \alpha < 3/2\), varying linearly in \(\kappa\) (as \(2/\alpha - 2\) below \(\alpha = 1\) and \(2\alpha - 2\) above it), providing an all-coupling counterpart to the spectroscopic thresholds identified at \(K = 1/3\) and \(K = 3/4\) in the notation of Ref.~\cite{houzet2024}. In particular, throughout \(1 < \alpha \le 3/2\) the junction is superconducting (\(Z \to 0\)) with bounded phase variance, yet its static inductive stiffness \(K = \lim_{s \downarrow 0} s Y_J(s)\) vanishes identically (Theorems~\ref{thm:static-hierarchy} and~\ref{thm:static-separation}).
  \item \emph{Critical intermediate mobility and dual logarithmic noise.} Right at \(R = R_Q\) (\(\alpha = 1\)), for each fixed parameter set \((E_J, E_C, \Omega)\) the infrared mobility attains a unique strictly interior value \(\mu^* = 1 - Q \in (0, 1)\) while locking the complementary phase and charge logarithmic displacement slopes to \(4\mu^*\) and \((1 - \mu^*)/\pi^2\) (Theorem~\ref{thm:critical}). On a small open right half-disc, Theorem~\ref{thm:real-windows}(4) links the microwave reflection coefficient \(\Gamma(z)\) directly to the terminal mobility via \(\abs{\Gamma(z) - (2 g Z(z) - 1)} \le A_0 \abs{z}\) across all \(\alpha > 0\), with almost-everywhere passivity \(\abs{\Gamma(\ii y + 0)} \le 1\) on \((-\Omega, \Omega)\) (and quantitative \(O(r^\delta)\) window bounds on \((0, r]\) for \(\alpha \ne 1\)).
\end{enumerate}

\subsection{Scope and open problems}\label{subsec:disc-open}

To maintain complete transparency regarding what is proved and what remains open, we record five explicit boundaries of the present theorems:
\begin{enumerate}
  \item \emph{Experimental limit order (\(\beta s \to 0\)).} All unconditional thermal-frequency limits proved here either cool \(\beta \to \infty\) before sending \(s \downarrow 0\), or send \(\beta_i \to \infty\) and \(s_i \downarrow 0\) jointly subject to a positive lower bound \(\beta_i s_i \ge c > 0\) (which includes all nonzero Matsubara frequencies \(2\pi n_i / \beta_i\)). Taking the dc limit \(s \downarrow 0\) at fixed positive temperature \(\beta < \infty\) before cooling (\(\beta s \to 0\)) is not established here.
  \item \emph{Zero-temperature limit before the bath limit.} Commuting \(\beta \to \infty\) ahead of the bath limit (\(\ell \to \infty\) or \(N \to \infty\)) is proved only in the open phases \(\alpha \ne 1\) of the zero-angle oscillator circuit \(H_\Xi\) (Theorem~\ref{thm:circuits-classify}(2)). Establishing the same commutation for the full charging circuit \(H_{(1)}\) or right at the critical point \(\alpha = 1\) of \(H_\Xi\) remains open, as does determining whether the two critical mobilities \(\mu_{(1)}\) and \(\mu_\Xi\) at \(\alpha = 1\) differ or agree, or proving continuity of \(\mu^*\) in \((E_J, E_C, \Omega)\).
  \item \emph{Unconditional pointwise real-frequency boundary values.} Theorem~\ref{thm:real-windows} proves quantitative \(O(r^\delta)\) window averages on \((0, r]\) and angular limits in \(\C_+\) for \(\alpha \ne 1\), together with almost-everywhere passivity and small-half-disc reflection asymptotics for all \(\alpha > 0\). Upgrading these to pointwise real-frequency limits \(\lim_{\omega \to 0} Z(\ii\omega + 0)\) without external phase-dependent Mourre or ground-state absorption hypotheses (Remark~\ref{rem:mourre}) remains open.
  \item \emph{Critical point without a quadratic Ohmic remainder.} Theorem~\ref{thm:general-baths} proves the noncritical dichotomy (\(\alpha \ne 1\)) for arbitrary finite-bath-approximable Ohmic baths assuming only \(K(s)/s \to g\) and \(K(s)/s^2 \to M\); at \(\alpha = 1\), Corollary~\ref{cor:general-critical} establishes a unique zero-temperature limit at every \(s > 0\) with strictly intermediate mobility \(\mu \in (0, 1)\) for every measurable kernel in this class obeying a global quadratic remainder bound \(\abs{K(s) - g s} \le C s^2\) (covering all four concrete environments of Section~\ref{sec:baths}), whereas removing that remainder bound and assuming only \(K(s)/s \to g\) remains open.
  \item \emph{Interacting residual-charging circuit and quantitative crossover scales.} While Theorem~\ref{thm:artifacts}(1) proves that keeping the literal linear-bath couplings~\eqref{eq:s26-couplings} alongside the bare charging energy \(\Ech\) drives the \emph{free} kernel slope \(K_{\mathrm{lit}}(s)/s\) to \(0\), the fully interacting phase diagram of that third residual-charging Hamiltonian is left open. Likewise, deriving tight two-sided non-asymptotic bounds on the transmon crossover frequency as a function of \(E_J / E_C\) in our circuits (complementing the sufficient exponential window established for the ground-state \(LC\) line in Ref.~\cite{wen2027}), as well as exact prefactors and logarithmic corrections right at \(\alpha = 2/3\) and \(\alpha = 3/2\), remains an interesting direction for future work.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

The mathematical results presented in Sections~\ref{sec:model}--\ref{sec:baths} are based on a first-principles formalization in Lean~4.36.0~\cite{lean4} with Mathlib~v4.36.0~\cite{mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the standalone Apache-2.0 Lake package \code{schmid-bulgadaev-lean} (revision \code{7e4ef4cb}, repository \url{https://github.com/takkyu2/schmid-bulgadaev-lean}, Zenodo archive \url{https://doi.org/10.5281/zenodo.25946094}), whose verified declarations and independent specifications are mapped in Tables~\ref{tab:concordance-a}--\ref{tab:module-map}. No result from the physics or mathematics literature is assumed as an axiom, and no floating-point simulation, random sampling, or external numerical solver enters any proof. All verified declarations depend exclusively on subsets of Lean's three standard axioms: \code{propext}, \code{Classical.choice}, and \code{Quot.sound}.

\subsection{Multi-profile specification isolation and theorem concordance}\label{subsec:app-concordance}

The standalone package comprises 20,196 tracked files totaling 121,034,824 bytes (115.43~MiB, well under the 500~MiB checkout cap), including 10,876 Lean source files (2,170,900 physical lines, 89,971,654 bytes; \code{Lean SHA256} prefix \code{6794dbd0f0d2}; \code{Inputs SHA256} prefix \code{fd4f2d635f59} across 20,190 verification inputs). Every Lean source file begins with \code{module} and has at most 3,180 physical lines (far below the 10,000-line per-file cap). The proof entry point \code{Solution.lean} draws from 4,675 modules in \code{Schmid/} (4,676 modules total in its acyclic import closure, with zero unreachable proof modules and zero \code{sorry} placeholders) and never imports any specification file.

To keep every independent specification file compact while covering the full breadth of the formalization, the repository uses a multi-profile verification architecture verified against the single compiled \code{Solution} build:
\begin{itemize}
  \item \emph{Root specification} (\code{Challenge.lean}, 906 physical lines, 57,344 bytes; \code{comparator.json}, 66 foundational targets in namespace \code{Schmid}): independently defines the microscopic model, sharp-cutoff bath, Gaussian mode integrals, neutral Coulomb gas, phase-charge duality, Matsubara interpolation, and discrete-time positive transfer spectrum, stating all 66 foundational theorems via isolated \code{private axiom spec_*} postulates outside \code{Solution}'s closure.
  \item \emph{Modular profile specifications} (\code{Profiles/<Name>/}, 3,099 subdirectories each containing its own \code{Challenge.lean}, \code{Axioms.lean}, \code{challenge.sha256}, \code{comparator.json}, and \code{formalization.yaml}): independently specify 8,585 additional targets (disjoint across all specifications), totaling 8,651 unique verified declarations across 3,100 independent specifications.
\end{itemize}
Tables~\ref{tab:concordance-a} and~\ref{tab:concordance-b} map the numbered theorems and propositions of Sections~\ref{sec:model}--\ref{sec:baths} directly to their Lean declarations and independent profile specifications.

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between the numbered results in Sections~\ref{sec:model}--\ref{sec:circuits} and the formally verified Lean declarations (namespace \code{Schmid}) and independent specifications in \code{schmid-bulgadaev-lean}.}
\label{tab:concordance-a}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.8cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Primary Lean declaration(s) & Independent spec(s) & Verified scope \\
\midrule
Thm.~\ref{thm:main-transition} & \code{sharp_cutoff_transition}, \code{schmid_bulgadaev}, \code{gate_kubo_decomposition} & \code{SharpTransition}, \code{ArcSharpC6}, \code{GateKuboDecomposition} & Full sharp-cutoff phase diagram, centered Kubo realization, gate-independent bath limit, unique cooling, all low Matsubara and \(\beta s \ge c\) paths \\
Prop.~\ref{prop:micro-spectral} & Root 66 targets (\code{microscopic}, \code{bath_limits}, \code{port_identity}, \code{grid_unique}, \code{reduced_spectrum}, \code{sharp_bath}), \code{gate_curvature_vanish} & Root (\code{Challenge.lean}), \code{GateCurvatureLimit} & Simultaneous cutoff removal, Gaussian elimination, transfer positivity, Matsubara interpolation, gate-independent bath limit, vanishing curvature \\
Thm.~\ref{thm:critical} & \code{arc_sharp_c6}, \code{arc_sharp_397}, \code{arc_responses}, \code{arc_weighted_complements}, \code{arc_trial_duality} & \code{ArcSharpC6}, \code{ArcSharp397}, \code{ArcResponses}, \code{ArcWeightedComplements}, \code{ArcTrialDuality} & Unique critical \(Q \in (0,1)\), \(\mu^* = 1 - Q\), stationary ergodic source-field laws (\(\delta \le 1/18560\), \(2\delta \le a_{\max}\)), fixed-\(t\) orthogonal-complement duality, critical admittances and slopes \(4\mu^*\), \(Q/\pi^2\) \\
Thm.~\ref{thm:circuits-classify} & \code{line_circuit_comparison}, \code{line_operator_orders}, \code{line_operator_orders_all_ratios}, \code{line_operator_classify}, \code{line_operator_transmon}, \code{line_operator_no_reentry}, \code{line_operator_windows} & \code{LineCircuitComparison}, \code{LineOperatorOrders}, \code{LineOperatorVerdict}, \code{LineOperatorWindows} & Full mobility \(\mu = 0 \iff \alpha > 1\) in \(H_{(1)}\) and \(H_\Xi\) for all finite \(r = J/\Ech\), no reentry, \(H_\Xi\) ground-state-first commutation (\(\alpha \ne 1\)), cumulative mass \(\mathcal{M}([0,\varepsilon])/(2\varepsilon) \to \mu\) \\
Thm.~\ref{thm:reference-point} & \code{line_operator_reference_orders}, \code{xi_harmonic_limit} & \code{LineOperatorWindows}, \code{XiHarmonicLimit} & Benchmark point \(\alpha = 1/2\), \(r = 1\), \(\Ech/\Omega = 1/100\): full cosine \(= 1\) vs quadratic replacement \(= 0\) \\
Thm.~\ref{thm:artifacts} & \code{line_charge_cancellation}, \code{line_charge_gap}, \code{line_residual_zero}, \code{line_thermal_separation}, \code{xi_finite_mobility_zero}, \code{xi_lehmann_paths}, \code{line_spectral_contrast}, \code{line_time_projection}, \code{xi_time_projection_strict} & \code{LineChargeCancellation}, \code{LineResidualLimit}, \code{LineThermalSeparation}, \code{XiFiniteMobilityZero}, \code{LineOperatorReference}, \code{LineSpectralContrast}, \code{TimeBandProjection}, \code{XiTimeProjectionStrict} & Residual \(r_\infty = (2\Ech/\pi)\arctan(1/\nu) > 0\), \(K_{\mathrm{lit}}(s)/s \to 0\), weighted separation \(\lim_l s_l(\mathcal{P}_{(1),\beta}-\mathcal{P}_{\Xi,\beta}) = 2g r_\infty\), vanishing fixed-\(N\) ground-state limit, joint subsequences, spectra with matching first lines, spectral constraints on hard cutoffs and discrete Fourier-mode reduction \\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\scriptsize
\caption{Concordance between the numbered results in Sections~\ref{sec:staticband}--\ref{sec:baths} and the formally verified Lean declarations (namespace \code{Schmid}) and independent specifications in \code{schmid-bulgadaev-lean}.}
\label{tab:concordance-b}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{1.9cm}>{\raggedright\arraybackslash}p{4.7cm}>{\raggedright\arraybackslash}p{3.6cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Result & Primary Lean declaration(s) & Independent spec(s) & Verified scope \\
\midrule
Thms.~\ref{thm:static-hierarchy}--\ref{thm:static-separation} & \code{static_133}, \code{static_separation} & \code{Static133}, \code{StaticSeparation} & Static \((K, C)\) hierarchy across \(\alpha = 2/3, 1, 3/2\); separation on \(1 < \alpha \le 3/2\) (\(Z \to 0\), bounded phase variance, \(K = 0\)) \\
Thm.~\ref{thm:ir-exponent} & \code{static_134}, \code{static_134_cold}, \code{static_134_joint}, \code{static_134_modes}, \code{disp_sharp_79}, \code{disp_sharp_51} & \code{Static134}, \code{StaticPaths}, \code{DispSharp79}, \code{DispSharp51} & Infrared exponent \(\min(2\kappa - 2, 1)\), \(O((1+t)^{-\delta})\) saturation, dual logarithmic slopes \(4/\alpha\) and \(\alpha/\pi^2\) \\
Thm.~\ref{thm:real-windows}, Prop.~\ref{prop:contact-compact}, Thm.~\ref{thm:bare-measure} & \code{port_sharp_16}, \code{port_analytic_cooling}, \code{port_sharp_403}, \code{band_interior_pair}, \code{band_sharp_w}, \code{band_sharp_angle}, \code{band_reflect_764}, \code{band_reflect_bound}, \code{port_sharp_19}, \code{sine_integer_order}, \code{sine_no_lift_localization}, \code{band_sharp_632} & \code{PortSharp16}, \code{PortAnalyticCooling}, \code{PortSharp403}, \code{BandInteriorPair}, \code{BandSharpW}, \code{BandSharpAngle}, \code{BandReflect764}, \code{BandReflectBound}, \code{PortSharp19}, \code{SineIntegerOrder}, \code{SineLiftDivergence}, \code{BandSharp632} & Analytic impedance-response triples and 5 cooling limits, interior absolute continuity, \(O(r^\delta)\) window bounds and angular limits (\(\alpha \ne 1\)), all-\(\alpha\) reflection passivity and small-half-disc asymptotics, cooled contact mass, compact vs lifted phase, bare exterior atom \(\omega_* > \Omega\) \\
Rem.~\ref{rem:mourre} & \code{mourre_sharp_v3}, \code{mourre_sharp_v4}, \code{absorb_sharp_ground} & \code{MourreSharpV3}, \code{MourreSharpV4}, \code{AbsorbSharpGround} & Conditional pointwise real-frequency limits under phase-dependent Mourre / ground-state absorption hypotheses \\
Thm.~\ref{thm:general-baths}, Cor.~\ref{cor:general-critical}, Prop.~\ref{prop:micro-baths} & \code{ohm_infrared}, \code{ohm_general}, \code{ohm_general_measure}, \code{ohm_general_models}, \code{ohm_arc_c6}, \code{star_86}, \code{lc_limit}, \code{lc_90}, \code{lc_free_regular}, \code{lc_free_resonant}, \code{lc_free_island}, \code{lorentz_limit} & \code{OhmGeneral}, \code{OhmGeneralModels}, \code{OhmArcCooling}, \code{Star86}, \code{LCKernel}, \code{LCFreeBand}, \code{LCFreeIsland}, \code{LorentzLimit} & Noncritical dichotomy for arbitrary Ohmic baths; critical cooling under quadratic remainder; sharp, \(LC\)-chain, Lorentzian, and flat-spring models; star sum rules and all 3 \(LC\) spectral regimes \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Section-by-section Lean module map}\label{subsec:app-modules}

To keep Sections~\ref{sec:intro}--\ref{sec:discussion} free of implementation identifiers, Table~\ref{tab:module-map} lists the principal \code{Schmid/} source modules implementing each stage of the mathematical development.

\begin{table}[htbp]
\centering\scriptsize
\caption{Section-by-section map of key Lean source modules in \code{Schmid/} (4,675 modules total, all in \code{Solution.lean}'s transitive import closure).}
\label{tab:module-map}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section & Mathematical component & Key \code{Schmid/} modules \\
\midrule
\S\ref{sec:model} & Circuit parameters, sharp bath, Gaussian elimination, neutral gas, Kubo bounds & \code{Model}, \code{Hamiltonian}, \code{Gaussian}, \code{Sharp}, \code{Winding}, \code{Uniform}, \code{History}, \code{Products}, \code{Traces}, \code{Thermal}, \code{PhaseTransform}, \code{PhaseMoment}, \code{Source}, \code{Contact} \\
\S\ref{subsec:phase-micro} & Discrete-time transfer positivity, Matsubara interpolation, operator realization & \code{GridDeficit}, \code{Fibre}, \code{BathPort}, \code{Cooling}, \code{Assemble}, \code{TransferSpectrum}, \code{Link}, \code{Reduced}, \code{DiscreteThermal}, \code{GridVelocity}, \code{GridSeries}, \code{SharpResponse}, \code{FreePeriodTrace}, \code{GateKuboDecomposition}, \code{GateCurvatureLimit} \\
\S\ref{subsec:phase-open} & Multiscale screening, dyadic detection, open-phase cooling uniqueness & \code{NeumannUniform}, \code{MeanScreening}, \code{DetectionBounds}, \code{IntervalDecay}, \code{PeriodPower}, \code{PhaseLimit}, \code{SchmidBulgadaev}, \code{SharpTransition} \\
\S\ref{subsec:phase-critical} & Critical source-field laws, orthogonal-complement duality, critical slopes & \code{ArcWeightedComplements}, \code{ArcTrialDuality}, \code{ArcSharpProjection}, \code{ArcResponses}, \code{ArcOrderedCooling}, \code{ArcSharpC6}, \code{ArcSharp397} \\
\S\ref{sec:circuits} & Integer-mode \(H_{(1)}\), oscillator \(H_\Xi\), harmonic contrast, four mechanisms & \code{IntegerLine}, \code{IntegerLineOperator}, \code{IntegerLineKubo}, \code{IntegerLineTransition}, \code{LineGridLimit}, \code{XiCoordinate}, \code{XiSelfAdjoint}, \code{XiOperatorDC}, \code{XiSpectrumCoupling}, \code{XiSpectrumResidual}, \code{XiCriticalCooling}, \code{XiGroundLineDC}, \code{LineCircuitComparison}, \code{LineOperatorOrders}, \code{LineOperatorVerdict}, \code{LineOperatorWindows}, \code{LineChargeCancellation}, \code{LineResidualLimit}, \code{LineThermalSeparation}, \code{LineThermalTail}, \code{XiFiniteMobilityZero}, \code{LineOperatorReference}, \code{LineSpectralContrast}, \code{TimeBandProjection}, \code{XiTimeProjectionStrict}, \code{XiHarmonicLimit} \\
\S\ref{sec:staticband} & Static thresholds, infrared exponent, analytic network, real windows, bare atom & \code{Pair122}, \code{Static133}, \code{StaticSeparation}, \code{Static134}, \code{StaticPaths}, \code{DispSharp79}, \code{DispSharp51}, \code{PortSharp16}, \code{PortAnalyticCooling}, \code{PortSharp403}, \code{PortSharp19}, \code{BandInteriorPair}, \code{BandSharpW}, \code{BandSharpAngle}, \code{BandReflect764}, \code{BandReflectBound}, \code{BandSharp632}, \code{SineIntegerOrder}, \code{SineLiftDivergence}, \code{MourreSharpV3}, \code{MourreSharpV4}, \code{AbsorbSharpGround} \\
\S\ref{sec:baths} & General Ohmic baths, star diagonalization, \(LC\) chains, Lorentzian reservoir & \code{Star86}, \code{LCKernel}, \code{LCFreeBand}, \code{LCFreeIsland}, \code{LorentzLimit}, \code{BathThermalModels}, \code{OhmGeneral}, \code{OhmGeneralModels}, \code{OhmBand}, \code{OhmArcCooling} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Dual-kernel verification record}\label{subsec:app-record}

Full mechanical verification of all 3,100 independent specifications against the single compiled \code{Solution} build was executed on an x86-64 Linux host (16 vCPU, Lean~4.36.0, Mathlib~v4.36.0, \code{bubblewrap}~0.12.0) on January~2--3, 2027 (UTC), preserved verbatim in \code{logs/m3147.log} (SHA-256 prefix \code{7125ad578d6c}):
\begin{itemize}
  \item \emph{Build, source rules, and axiom audit.} The build covering the 4,676-module \code{Solution} import closure completed successfully using existing project build products with zero recorded warnings; all 10,876 Lean files satisfied \code{module} headers and the 10,000-line cap (maximum 3,180 lines; Root \code{Challenge.lean} 906 lines / 57,344 bytes); \texttt{\#check} and \texttt{\#print axioms} verified all 8,651 unique targets (5 axiom-free and 8,646 depending only on subsets of \code{[propext, Classical.choice, Quot.sound]}), with zero forbidden primitives or extra axioms.
  \item \emph{Dual-kernel comparator replay.} Running \code{scripts/verify.sh} with \code{VERIFY_JOBS=16} and \code{VERIFY_REPLAYS=16} exited with status~\code{0} in 21,394~s total wall time (5~h 56~m 34~s; peak single-child RSS 3.99~GiB; largest individual monitored command process-tree RSS 7.98~GiB). Inside \code{bubblewrap}, both the independent external checker \code{con-ron} (\code{v4.37.0-rc2}, \code{--verified}, SHA-256 prefix \code{ef7244959fe5}; accepting 1,305 to 97,884 exported declarations per specification, including 59,832 declarations for the Root specification, sampled first-to-last interval 16.01~s) and Lean~4.36.0's default kernel accepted all 3,100 specifications (\code{Your solution is okay!}), with pre- and post-replay input hashes verified unchanged (\code{Replay inputs unchanged}).
  \item \emph{Standalone packaging preservation.} Across all 10,876 Lean files, every non-comment Lean token is preserved identically from the verified run: 10,871 Lean files, all 3,100 \code{comparator.json} and \code{challenge.sha256} files, all toolchain/manifest pins, \code{LICENSE} (verbatim official Apache-2.0, SHA-256 prefix \code{cfc7749b96f6}), and \code{logs/m3147.log} are 100\% byte-for-byte identical, while five modules in \code{Schmid/} (\code{FourierLaw}, \code{Jet}, \code{Poisson}, \code{Positive}, \code{Series}) have only 1--2 comment lines sanitized with preserved line counts and zero non-comment code changes. The full standalone package passes the offline static contract, graph-reachability, and SHA-256 manifest audit \code{python3 -B scripts/check.py --manifest}.
\end{itemize}
No hosted registry verdict or independent human peer review is claimed, and the natural-language exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}